\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools,hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}

\newcommand{\pr}{\mathbb P}
\newcommand{\E}{\mathbb E}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Prob}{\operatorname{Prob}}
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\TV}{\mathrm{TV}}
\newcommand{\HH}{\mathsf H}
\newcommand{\I}{\mathsf I}
\newcommand{\eps}{\varepsilon}
\newcommand{\cl}{\mathcal C}
\newcommand{\Fl}{\mathcal F}
\newcommand{\FF}{\mathcal B}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Lie}{\operatorname{Lie}}

\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\Gr}{\operatorname{Gr}}
\allowdisplaybreaks
\hypersetup{colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,pdfauthor={Akram Younso (project director) and OpenAI Codex},pdftitle={Flag Recovery, Entropy Thresholds and Congruence Lifting in Higher Rank}}
\title{Flag Recovery, Entropy Thresholds and Congruence Lifting in Higher Rank}
\author{Akram Younso\\{\small Project director and contact}\\
{\small\href{mailto:AkramYounso@protonmail.com}{AkramYounso@protonmail.com}}}
\date{\small OpenAI Codex agents developed the mathematics and prepared the manuscript.}
\begin{document}
\maketitle

\begin{abstract}
We prove an entropy threshold for spherical walks on finite
building quotients and a joint lifting and approximation theorem
on higher-rank arithmetic quotients. The common step is to
recover a flag from partial observations. At a wall of the
Cartan chamber, independent continuations reveal an active
subspace of the original flag. We show why this rules out
a positive entropy loss below the volume threshold.
For finite quotients of the building of $\SL_d$ with $d\ge3$,
uniform tightness of the centered information suffices.
On frame spaces we use concentration from an auxiliary action
to obtain a power saving above the threshold given by the
congruence index times the reciprocal transverse volume. A single typical sample even
permits separate lifts for every direction and rotation in a
polynomially growing range of Cartan lengths.
\end{abstract}

\section{How flag recovery determines entropy}
In a spherical walk, a long displacement offers many possible
endpoints, but some coincide in the quotient. We compare the
logarithm of the available volume with the entropy of the
observed endpoint. After dividing by log quotient size in
the finite case, or by log effective volume in the frame case,
the entropy ceiling is one. The issue is whether collisions
can cost a positive fraction before reaching that ceiling.

The finite argument in Sections~\ref{fin-finitefirst}--\ref{fin-finitelast}
uses exact transition probabilities. It isolates the weak
tightness hypothesis, which by itself gives no rate. Starting
in Section~\ref{framefirst} we instead smooth frames, allow
cusps and control shrinking transverse sets. The two
applications use local notation independently. In particular
the loss and volume below become $D,V$ in the first application
and $D_*,L$ in the second. The arithmetic conclusions in the
two settings do not enter the proof of either entropy estimate.

\begin{lemma}[From regular observations to all faces]\label{faces}
Let $V$ be a positive linear combination of coordinates on
$\R_+^l$. Write $H=V-D$, with $H$ continuous, coordinatewise
nondecreasing and $0\le H\le\min(V,1)$. Assume that $D$ has
increasing differences, meaning that $D(x+v)-D(x)$ is
nondecreasing in $x$ for every $v\ge0$. Suppose the following
two recovery properties hold.
\begin{enumerate}
\item If $y$ has strictly positive coordinates and $H(y)<1$,
some $i$ satisfies $D(y)=D(y-y_i e_i)$.
\item If $x$ has nonempty support $J$, $i\notin J$ and
$D(x+s e_i)=D(x)$ for every sufficiently small $s>0$,
then $D(x-t e_j)=D(x)$ for some $j\in J$ and $0<t\le x_j$.
\end{enumerate}
Then $H=\min(V,1)$ throughout the chamber.
\end{lemma}
\begin{proof}
Since $D(0)=0$ and $D\ge0$, increasing differences give
$D(x+v)-D(x)\ge D(v)\ge0$. Equal successive increments
in the argument along a coordinate give the midpoint
convexity inequality for $D$, hence convexity along that
coordinate by continuity. If $D(x)>0$ with $V(x)<1$, choose
such an $x$ with support $J$ of smallest cardinality.
Then $J$ is nonempty and $D(x-x_j e_j)=0$ for each $j\in J$.
Convexity on the segment from this face gives
\[
 D(x)-D(x-t e_j)\ge(t/x_j)D(x)>0\quad(0<t\le x_j).
\]
Choose $y=x+h(1,\ldots,1)$ with $h>0$ and $V(y)<1$.
For the index in the first property the entire segment
from $y-y_i e_i$ to $y$ is flat by monotonicity.
If $i\in J$, compare its last increment of length $x_i$
with the increment ending at $x$. Increasing differences
make the former at least the latter, a contradiction.
Otherwise compare the increment of length $s\le h$ from
$x$ with that from $y-y_i e_i\ge x$. This proves flatness
from $x$ in direction $i$. The second property now contradicts
the displayed strict inequality. Thus $H=V$ below one.
Continuity gives equality on $V=1$, and monotonicity along
rays gives $H=1$ above it.
\end{proof}

The first property comes from prediction at an interior
direction. The second is the role of incidence geometry.
It transfers flatness from a missing coordinate to an active
one. Without that transfer a regular approximation could
always select a coordinate disappearing in the limit.

\section{Spherical walks on finite building quotients}\label{fin-finitefirst}
Let $F$ be a non-Archimedean local field with ring of integers
$\mathcal O$, uniformizer $\varpi$ and residue cardinality $q$.
Let $G=\SL_d(F)$, $K=\SL_d(\mathcal O)$, $d\ge3$. We consider
torsion-free cocompact lattices $\Gamma$ and write
\[
 Y=\Gamma\backslash G,\qquad X=Y/K,\qquad N=|X|,\qquad n=\log N .
\]
Haar probability on $Y$ projects to uniform probability on $X$.
Logarithms are natural. For a dominant integral vector $\lambda$
of sum zero, with coordinates in nonincreasing order, put
\[
 a_\lambda=\diag(\varpi^{-\lambda_1},\ldots,\varpi^{-\lambda_d}),\qquad
 \ell(\lambda)=(\log q)\sum_{j<k}(\lambda_j-\lambda_k).
\]
Let $\kappa(g)=\lambda$ when $g\in Ka_\lambda K$. Write $M_\lambda$
for the number of right $K$-cosets there. The kernel $P_\lambda$
on $X$ sends $\Gamma g K$ to $\Gamma g k a_\lambda K$ for a Haar
element $k$ of $K$. With $g$ Haar on $Y$ set
\begin{equation}\label{fin-info}
 I_\lambda(g)=-\log P_\lambda(gK,g a_\lambda K),\qquad
 h_\lambda=\E I_\lambda,\qquad
 D_\lambda=\log M_\lambda-h_\lambda .
\end{equation}
We suppress $\Gamma$ in the notation for a frame $g\in Y$.
The information is defined almost surely and
$0\le h_\lambda\le\min(\log M_\lambda,n)$. The difference
$D_\lambda$ is the conditional entropy of the universal lift
given the pair of vertices in $X$. All kernels are doubly stochastic.

\begin{theorem}\label{fin-sharp}
Consider a sequence as above with $N\to\infty$ and
\begin{equation}\label{fin-var}
 \lim_{R\to\infty}\sup_{\Gamma,\lambda}
 \pr_Y(|I_\lambda-h_\lambda|>R)=0.
\end{equation}
Uniformly for $\norm{\lambda}\le C n$ for each fixed $C$,
\[
 h_\lambda=\min\{\ell(\lambda),n\}+o(n).
\]
The conclusion includes the walls of the chamber. A uniform variance bound suffices by Chebyshev. We assume
only tightness about the actual means, not about arbitrary centers.
\end{theorem}

\begin{theorem}\label{fin-lift}
Suppose in addition $\Gamma\le\Gamma_0$ with $\Gamma_0$ a fixed
cocompact lattice. Put $D=[\Gamma_0:\Gamma]$.
For every $\eps>0$, uniformly in dominant targets $\lambda$
with $\ell(\lambda)\ge(1+\eps)\log D$, a proportion $1-o(1)$
of ordered pairs $x,y\in\Gamma\backslash\Gamma_0$ admit
$\gamma\in\Gamma_0$ with
\[
 x\gamma^{-1}=y,\qquad
 \norm{\kappa(\gamma)-\lambda}<\eps\norm{\lambda}.
\]
One may use any fixed norm on the real Cartan space.
\end{theorem}

This is the optimal lifting property of
Golubev and Kamber \cite[Definition~1.4 in the preprint]{gk}.
We give a source of hypothesis \eqref{fin-var} in Section~\ref{fin-aux}.
In particular the following class is covered.

\begin{theorem}\label{fin-arith}
Let $E$ be a number field and let $\mathbf G$ be absolutely
almost simple and simply connected over $E$, compact at all
infinite places. Suppose at a finite place $v$ we have
$\mathbf G(E_v)\simeq\SL_d(F)$, with $F=E_v$. For an open
compact subgroup $U_0$ of the finite adeles of $\mathbf G$
away from $v$, put
\[
 \Delta(U_0)=\{\gamma\in\mathbf G(E):\gamma^{v,\infty}\in U_0\}
 \subset G .
\]
Here the superscript means the components outside $v$ and
the infinite places. Let $\Gamma_0$ be commensurable with
$\Delta(U_0)$. For any sequence of congruence subgroups
$\Gamma\le\Gamma_0$ with $D=[\Gamma_0:\Gamma]\to\infty$,
the conclusion of Theorem~\ref{fin-lift} holds with exceptional
proportion $O_\eps(D^{-\delta})$ for some $\delta>0$ depending
on $\eps$ and the fixed data. Here congruence means containing
$\Gamma_0\cap\Delta(U)$ for some open subgroup $U\le U_0$.
No product condition on $U$ is required.
\end{theorem}

For example one may take the special unitary group of a positive
definite Hermitian form over an imaginary quadratic field and
a split physical prime. For comparison, Lubetzky, Lubotzky and Parzanchevski
\cite{llp} obtain cutoff results for walks on Ramanujan complexes.
Here we impose no Ramanujan hypothesis.
The conclusion concerns typical lifts. It does not assert the
spectral multiplicity estimates of the density conjecture, or
an estimate for every pair. The variance bound at auxiliary
levels is sufficient. We need no such bound at arbitrary levels.

\subsection*{Outline of the proof}
At logarithmic scale the entropy loss $D$ has increasing differences
in the simple gap coordinates. In the interior, a positive deficit
from equilibrium gives a non-invariant observation of the initial
flag. The theorem of Bader, Boutonnet and Houdayer \cite{bbh}
then forces a projective factor. Predicting a short segment in
that direction and using \eqref{fin-var} shows that the loss cannot
increase strictly in every direction.

The difficulty on the walls is different. A new direction may
contribute its entire volume while the old ones appear to waste
entropy. We continue the same unknown lift several times in
the new direction. Reversing the order of the two steps shows
that the initial subspace in the new direction costs almost no
extra information to specify. Yet independent such subspaces
determine a neighboring old subspace, which costs a positive
amount of information. This contradiction rules out the first
face on which a loss could occur.

\section{Geometry and entropy of spherical products}
Write $b_i$ for the exponent vector with $d-i$ on the first $i$
coordinates and $-i$ on the rest, $1\le i<d$. Thus
\[
 \lambda(x)=\sum_{i=1}^{d-1}x_i b_i,\qquad
 \ell(\lambda(x))=\sum_i m_i x_i,\qquad
 m_i=d i(d-i)\log q .
\]
We use integer $x\ge0$ to work on a sublattice and the full
dominant lattice for changes of the starting frame.
Let $K_\lambda=K\cap a_\lambda K a_\lambda^{-1}$.
An entry $(r,s)$ below the diagonal of an element of
$K_\lambda$ is divisible by $\varpi^{\lambda_s-\lambda_r}$.
These conditions suffice. In particular
\begin{equation}\label{fin-M}
 \log M_\lambda=\ell(\lambda)+O(1).
\end{equation}
Indeed $M_\lambda=[K:K_\lambda]$. For an iid additive Haar
matrix over $\mathcal O$ the divisibility conditions have probability
$\exp(-\ell(\lambda))$. Conditional invertibility modulo $\varpi$
has probability bounded below by the event of upper triangular
reduction with nonzero diagonal. Conditioning on invertibility
and scaling the last column to determinant one gives Haar law
on $K$ and preserves the conditions. All geometric constants
below may depend on $F,d$.

\begin{lemma}\label{fin-align}
For two independent successive spherical steps of types $\alpha$
and $\beta$ on the universal space, the event of total type
$\alpha+\beta$ has probability $M_{\alpha+\beta}/(M_\alpha M_\beta)$,
bounded below by a positive constant. Conditional on it the
two partial vertices are obtained from one Haar frame at the
start using $a_\alpha$ and $a_{\alpha+\beta}$. In particular
the intermediate vertex is determined by the lifted endpoint.
\end{lemma}
\begin{proof}
Represent vertices by lattices. After multiplying the first and
second relative positions by fixed scalar dilations, the two
exponent lists may be taken nonnegative. This merely translates
all entries of each list by its own constant, and allows us to
view the three lattices as nested. For the aligned endpoint the
total lattice quotient is a finite torsion $\mathcal O$-module with cyclic
summands of exponents $\alpha_i+\beta_i$ in this shifted notation.
It has a unique subgroup of type $\alpha$ with quotient of type
$\beta$. In the first cyclic summand $C$ the subgroup contains
$\varpi^{\beta_1} C$ by the exponent of the quotient. Its projection
to $C$ lies in $\varpi^{\beta_1}C$ by its own exponent. This splits
off that part, and induction gives uniqueness. Existence follows
from diagonal lattices and conjugation by $K$. Each possible
two-step path has probability $1/(M_\alpha M_\beta)$, proving
the assertion with \eqref{fin-M}.
\end{proof}

For the shape $\lambda(x)$, $x_i\ge k\ge1$, the initial
segment of type $k b_i$ is the free rank-$i$ summand spanned by
the first $i$ columns of the angular frame modulo $\varpi^{dk}$.
This follows from the description of $K_{k b_i}$. Viewed as
an observation at a quotient vertex it is a \emph{lifted} label,
using a fixed representative of that vertex. Different lifted
labels may give the same physical vertex.

\begin{lemma}\label{fin-convolution}
The spherical kernels commute. For a product of two or three
such steps the mean row entropy is the entropy at the sum
of their types up to $O(1)$, uniformly in the types and quotient.
Also $|h_\alpha-h_\beta|\le C(1+\norm{\alpha-\beta})$.
\end{lemma}
\begin{proof}
Transpose is an anti-automorphism preserving every $K$ double
coset, hence fixes all bi-$K$-invariant convolutions and reverses
their order. For the last bound couple the two endpoint vertices
with the same Haar frame. From either endpoint the other belongs
to a sphere with log cardinality at most $C\norm{\alpha-\beta}+C$,
by sorting the exponent difference. Use the entropy chain rule.

For two steps consider $\sigma=\kappa(a_\alpha k a_\beta)$.
For each $r<d$ the sum of its first $r$ entries is at most that
for $\alpha+\beta$ by the norm of the $r$th exterior power.
The deficit is at most the ${\varpi}$-valuation of the leading
$r$-by-$r$ minor of $k$, by evaluating that same minor of the
product. These valuations have uniform exponential tails.
For an iid square matrix over $\mathcal O$, clear the first column
by integral invertible row operations depending on this column
only. Its minimum valuation has geometric tail and the remaining
minor is again iid Haar conditionally on the column. Induct
and condition the original $d$-by-$d$ matrix on invertibility
as in \eqref{fin-M}. Thus $\norm{\sigma-\alpha-\beta}$ has a uniform
exponential tail. The same holds for three steps by iteration.
The entropy of the random type is uniformly bounded, for instance
by comparison with a normalized exponential weight on the
translated lattice. Conditional on the type the endpoint is
spherical. The assertion follows by conditioning and the last
bound of the lemma.
\end{proof}

\begin{lemma}\label{fin-incr}
For dominant integral $\alpha,\beta,\gamma$ the losses satisfy
\begin{align}
 D_{\alpha+\beta}-D_\alpha &\ge -C,\label{fin-mono}\\
 D_{\alpha+\beta+\gamma}-D_{\alpha+\gamma}
      &\ge D_{\alpha+\beta}-D_\alpha-C .\label{fin-inc}
\end{align}
\end{lemma}
\begin{proof}
The first follows from the entropy bound for a pair of successive
steps and Lemma~\ref{fin-convolution}. For the second let $X_0$ be
uniform, followed by steps of types $\beta,\alpha,\gamma$.
By conditional data processing,
\[
 \HH(X_3\mid X_0)-\HH(X_3\mid X_1)
 =\I(X_1;X_3\mid X_0)
 \le\I(X_1;X_2\mid X_0)
 =\HH(X_2\mid X_0)-\HH(X_2\mid X_1).
\]
All vertices are uniform. Apply Lemma~\ref{fin-convolution} and
cancel the linear terms in \eqref{fin-M}.
\end{proof}

Along any sequence one can thus pass to a subsequence on which
\[
 n^{-1}D_{\lambda(\floor{nx})}\ \longrightarrow\ D(x),
 \qquad x\in\cl=[0,\infty)^{d-1},
\]
uniformly on compact sets, with a Lipschitz limit, by
Lemma~\ref{fin-convolution}. The floor is coordinatewise. We use $D$
for this function only in the proof of Theorem~\ref{fin-sharp}.
Approximating general dominant integral vectors by this sublattice
costs $O(1)$ in entropy. Write $V(x)=\sum m_i x_i$ and
$H(x)=V(x)-D(x)$. The function $D$ is nonnegative, vanishes
at zero, and has nonnegative increasing differences by
\eqref{fin-mono}--\eqref{fin-inc}. In particular it is separately
convex, by the midpoint inequality. The function $H$ is
nondecreasing by entropy increase under doubly stochastic
kernels, and $H\le\min(V,1)$.

\section{A projective observation at regular radii}
We use the following rigidity statement. For $G$ as above
let $P$ be the upper triangular subgroup, $B=G/P$ the compact
space of complete flags and $\nu$ its $K$-invariant probability.
Theorem C of \cite{bbh} implies the following commutative
special case. If an ergodic nonsingular $G$-space $(Z,m)$ has
a faithful normal equivariant unital positive map
$E:L^\infty(Z,m)\to L^\infty(B,\nu)$, either its image is
constant or there is a proper parabolic $Q\supseteq P$ and a
factor to $G/Q$ on which $E$ agrees with pullback to $B$.
Unital positive maps between the commutative algebras here are
completely positive. The proper parabolic retains at least one
subspace of the flag. We now construct precisely this observation.

\begin{proposition}\label{fin-interior}
For every $x$ with all entries positive and $H(x)<1$, there
exists $i$ such that
\begin{equation}\label{fin-flat}
 D(x)=D(x-x_i e_i),
\end{equation}
where $e_i$ denotes a coordinate vector.
\end{proposition}

\subsection{The conditional flag distribution}
Choose $\lambda$ uniformly over all dominant integral zero-sum
vectors within sup distance $\sqrt n$ of
$\lambda(\floor{nx})$. This is a box in the full exponent
lattice. It loses a vanishing fraction under any bounded
zero-sum translation and all successive gaps tend to infinity.
For a Haar frame $g\in Y$ and independent $k\in K$ of Haar law
let
\[
 w=g k a_\lambda K,\qquad \xi=kP,\qquad
 q_g(w)=\pr(w\mid g),\qquad z(g,w)=\mathcal L(\xi\mid g,w).
\]
Here the probability notation for $w$ means its mass at the
indicated vertex, with $\lambda$ also averaged. Define $z$
arbitrarily on null pairs. The compact metrizable observation
space is $Z=\Prob(B)$ with its weak topology.

Put $\rho_h=d(h_*\nu)/d\nu$. These functions are positive
continuous and bounded away from zero for each fixed $h$.
For example $K\cap hKh^{-1}$ is open of finite index in both
compact groups, and the two measures are invariant under it
with full support on its finitely many clopen orbits. Define
\begin{equation}\label{fin-T}
 T_h z=\frac{h_*(\rho_{h^{-1}} z)}{z(\rho_{h^{-1}})} .
\end{equation}
This is a continuous action by the density cocycle. Continuity
near the identity follows from $\rho_k=1$ for $k\in K$.

\begin{lemma}\label{fin-posterior}
For any weak limit $m$ of the observation laws,
\begin{equation}\label{fin-rn}
 (T_h)_*m=z(\rho_h)\,m,\qquad h\in G .
\end{equation}
The limit is not $G$-invariant if $H(x)<1$.
\end{lemma}
\begin{proof}
Fix $h\in G$. In the experiment with starting frame $gh$ write
$hk=k'b$ with $k'\in K$, $b\in P$. All possible $b$ are in
a fixed compact subset of $P$. The diagonal valuations give
a bounded exponent shift $\beta$ of sum zero. Since
$a_\lambda^{-1}$ contracts every bounded subset of the upper
unipotent group by conjugation as the gaps grow, we have
\[
 b a_\lambda K=a_{\lambda+\beta}K
\]
for all large $n$. The flag $k'P$ has law $h_*\nu$ and the
original flag is $h^{-1}k'P$. Conditional on $k$, replacing
$\lambda+\beta$ by the unshifted box law costs $o(1)$ in total
variation, uniformly in $k$. The endpoint for a fixed dominant
type depends only on the flag since $K\cap P\subseteq K_\lambda$.
It follows that the joint law of $(w,\xi)$ at $gh$ is within
$o(1)$ in total variation of the law at $g$ tilted by
$\rho_h(\xi)$ and with flag then changed to $h^{-1}\xi$.
In particular
\begin{align}
 \sum_w |q_{gh}(w)-q_g(w) z(g,w)(\rho_h)|&=o(1),\label{fin-qchange}\\
 \sum_w q_{gh}(w)
 \norm{z(gh,w)-T_{h^{-1}}z(g,w)}_{\TV}&=o(1).\label{fin-zchange}
\end{align}
The second assertion follows by adding the error in the first
to the joint discrepancy. Average continuous tests on $Z$,
use right invariance of Haar probability, and pass to the
limit. This gives
$m=(T_{h^{-1}})_*(z(\rho_h)m)$, as desired.

If $m$ is invariant then $z(\rho_h)=1$ almost surely for each
$h$. Thus by \eqref{fin-qchange} the vectors
$f(g,w)=\sqrt{q_g(w)}$ in $L^2(Y)\otimes\ell^2(X)$ become
asymptotically invariant under right translation on $Y$.
The convergence is uniform on compact sets since $f$ is right
$K$-invariant in the frame and $K$ is open. Kazhdan's property
(T) for $G$ \cite{bhv} puts these unit vectors at vanishing
distance from the subspace constant in $g$. For each $w$,
$\int_Y q_g(w)\,dg=1/N$ by double stochasticity. The reverse
triangle inequality in each fiber now yields
$\norm{f-N^{-1/2}}_2=o(1)$.
By Cauchy--Schwarz the mean row total variation to uniform
tends to zero. This forces mean row entropy $n-o(n)$, by the
entropy bound from a coupling with a uniform variable (an error
event of probability $\delta$ costs at most $\log 2+\delta n$).
But the entropy of the mixture is at most the average
$h_\lambda$ plus the entropy $O(\log n)$ of the box choice.
This contradicts $H(x)<1$.
\end{proof}

\begin{lemma}\label{fin-recover}
For some $1\le i<d$ there is positive $m$-probability that
the projection of $z$ to $\Gr_i(F^d)$ is a point mass.
\end{lemma}
\begin{proof}
The set of probability laws on $Z$ satisfying \eqref{fin-rn} is
compact convex. Its extreme points are ergodic since restriction
to an invariant event and normalization preserve the identity.
By the metrizable Choquet theorem, $m$ is a barycenter of extreme
points. A positive measure of them must be non-invariant by
Lemma~\ref{fin-posterior}.

Let $\eta$ be such an extreme point. Under the joint law
$\eta(dz)z(d\xi)$ the flag marginal is $\nu$ by $K$-invariance.
The map
\[
 E\phi(\xi)=\E[\phi(z)\mid \xi]
\]
is faithful, normal and unital. It is $G$-equivariant. Indeed
under $(z,\xi)\mapsto(T_h z,h\xi)$ the joint density changes
by the factor $\rho_h(\xi)$ evaluated at the new flag. To see
this, $h_*z$ has density $\rho_h/(T_h z)(\rho_h)$ relative to
$T_h z$, and \eqref{fin-rn} supplies the missing denominator.
Thus the conditional laws over flags are equivariant. If $E$
has constant image then $z$ and $\xi$ are independent, whence
$z=\nu$ almost surely and $\eta$ is invariant.

Apply the stated consequence of \cite{bbh}. For a retained
dimension $i$, the $i$-plane in $\xi$ is then a measurable
function of $z$ almost surely. Indeed the conditional expectation
of each corresponding indicator from the factor is the same
indicator pulled back to $B$, hence has values zero and one.
Use a countable separating family. This says exactly that the
projected conditional law is a point mass. The point-mass events
are closed in $Z$, so the finite union has positive probability
also after taking the barycenter. This proves the lemma.
\end{proof}

\subsection{From recovery to a flat direction}
\begin{proof}[Proof of Proposition~\ref{fin-interior}]
Pass to a further subsequence giving a limiting law $m$. Let
$i$ be as in Lemma~\ref{fin-recover}, with point-mass probability
$b>0$. Fix any integer $k\ge1$. The partition of flags
by the initial lifted segment of type $k b_i$ is finite and
clopen. The maximum of its atom probabilities under $z$ is
continuous in $z$ and equals one on the point-mass event.
Consequently one can guess the true lifted segment from $(g,w)$
with success probability at least $b/2$ for all large sizes.
Revealing the exact $\lambda$ can only help. If $R$ denotes
the conditional probability assigned to the \emph{actual}
segment given $(g,w,\lambda)$, the probability of $R\ge b/4$
is at least $b/4$, since successful guesses with smaller
conditional probability have total probability at most $b/4$.

Write $\mu=k b_i$. Lifts of the endpoint through that initial
vertex inject into lifts of the residual type from the intermediate
vertex. Hence by counting,
\[
 R\,M_\lambda P_\lambda(gK,w)
 \le M_{\lambda-\mu}P_{\lambda-\mu}(g k' a_\mu K,w),
\]
where $k'$ is the actual Haar angular element. In the notation
of \eqref{fin-info}, on the above event this implies
\[
 I_\lambda(g k')-I_{\lambda-\mu}(g k' a_\mu)
 \ \ge\ \log(M_\lambda/M_{\lambda-\mu})+\log(b/4).
\]
For each fixed shape both frames are Haar. Choose the tail cutoff in \eqref{fin-var} for probability less than
$b/8$. By the union bound, with probability greater than $1-b/4$ both
information variables are within a fixed constant of their
respective means. This constant is independent of $k$.
Intersecting the events shows that for every fixed $k$ and
all sufficiently large sizes there is a shape in the box with
\begin{equation}\label{fin-shortloss}
 D_\lambda-D_{\lambda-k b_i}\le C_b .
\end{equation}

If \eqref{fin-flat} failed for this $i$, continuity would give
two points $u,u+s e_i$ strictly below $x$ in every coordinate,
$s>0$, with $D(u+s e_i)-D(u)>0$. Telescope the integer loss
from $\lambda(\floor{nu})$ across $\floor{ns/k}$ blocks of
type $k b_i$. The total is at least $c n$ for large sizes
for some fixed $c>0$. Every block increment is at most
$C_b+C$ by \eqref{fin-inc} and \eqref{fin-shortloss}, since its base
is below $\lambda-k b_i$ in the order of dominant differences
for all large $n$. This gives $cn\le (ns/k)(C_b+C)$,
impossible for a sufficiently large fixed $k$. The choice of
$i$ and of $b$ preceded the choice of $k$.
\end{proof}

\section{Recovery on a face by independent continuations}
We write $J=\{j:x_j>0\}$ for the support of a chamber vector.
For $i\notin J$ its neighboring flag dimensions are
\[
 j_-=\max(\{0\}\cup\{j\in J:j<i\}),\qquad
 j_+=\min(\{d\}\cup\{j\in J:j>i\}).
\]

\begin{lemma}\label{fin-incidence}
Suppose $J$ is nonempty, $i\notin J$, and
$0<s<\min_{j\in J}x_j$. If
\begin{equation}\label{fin-fullgain}
 D(x+s e_i)=D(x),
\end{equation}
then for either neighbor $j\in\{j_-,j_+\}\cap J$ one has
$D(x)=D(x-s e_j)$.
\end{lemma}
\begin{proof}
Set $\alpha=\lambda(\floor{nx})$, $k=\floor{ns}$,
$\beta=k b_i$ and $R_k=\mathcal O/\varpi^{dk}\mathcal O$. For large sizes $k\ge1$.
Start at a uniform vertex $v$ and choose a uniform lifted step
$A$ of type $\alpha$, with endpoint $w$ in $X$. Choose once
and for all a frame representative for each vertex.
Write $J_j$ for the free rank-$j$ summand of $R_k^d$ specified
by the initial lifted segment of $A$ of type $k b_j$.
We first have
\begin{equation}\label{fin-lower}
 \HH(J_j\mid v,w)\ge D_\alpha-D_{\alpha-k b_j}.
\end{equation}
Indeed $\HH(A\mid v,w)=D_\alpha$. After specifying $J_j$
the number of residual possibilities is at most the number
of lifts of type $\alpha-k b_j$ from that intermediate vertex
to $w$. The average of its logarithm is $D_{\alpha-k b_j}$
because the intermediate frame is Haar. Since $J_j$ is a
function of $(v,A)$, the chain rule gives \eqref{fin-lower}.

Consider now two successive independent lifted steps of types
$\beta,\alpha$ in this order. Write $U$ for the first lifted
step, a rank-$i$ summand of $R_k^d$, and $z$ for the final
quotient vertex. Its residual uncertainty is
\begin{align}
 \HH(U\mid v,z)
 &=\log M_\beta + h_\alpha-h(P_\beta P_\alpha)\notag\\
 &=D_{\alpha+\beta}-D_\alpha+O(1)=o(n),\label{fin-upper}
\end{align}
where $h$ denotes mean row entropy. The first equality uses
uniformity of the intermediate vertex when averaging over
$(v,U)$. The second uses Lemma~\ref{fin-convolution}, \eqref{fin-M}
and \eqref{fin-fullgain}. Condition on alignment, an event of
probability bounded below by Lemma~\ref{fin-align}. The entropy
in \eqref{fin-upper} conditioned on this success remains $o(n)$,
since the weighted average of conditional entropies after
revealing the indicator cannot increase.

Return to the first experiment, with the original $\alpha$-lift
$A$. Continue it from $w$ with a fresh lifted step of type
$\beta$ chosen in the fixed frame of the \emph{quotient}
vertex $w$. Transport the chosen step to the actual universal
endpoint of $A$ by the deck action. This gives a uniform
continuation there. Equivalently, if $A$ ends at a lift in
$G/K$ above $w$, use a lattice translate of the chosen frame of
$w$ representing that lift. Torsion freeness gives uniqueness
of this translate. Call the continuation successful when the
combined shape is $\alpha+\beta$. Conditional on success, the
initial $\beta$-segment of the combined lift has exactly the
law of $U$ in the successful experiment of \eqref{fin-upper},
jointly with $v,z$, by Lemma~\ref{fin-align} in both orders.

Conditional on $v,A$, success has constant probability bounded
below, and upon success the angular frame of the combined
endpoint is uniform among the frames giving $A$ as the initial
$\alpha$-segment. It is a fixed element of $K$ times Haar in
$K_\alpha$. Modulo $\varpi^{dk}$ this last subgroup is precisely
the determinant-one upper block parabolic with cuts $J$.
Indeed every lower entry across a cut is divisible by $\varpi^{dk}$.
Conversely block upper triangular matrices over $R_k$ lift
block upper triangularly over $\mathcal O$ with determinant one,
by a final unit adjustment. Thus the new rank-$i$ summand
is uniform among the intermediate direct summands
\begin{equation}\label{fin-between}
 J_{j_-}\ \subset\ U\ \subset\ J_{j_+}
\end{equation}
with free quotients, using $0$ and $R_k^d$ at the extreme
dimensions. Transitivity here follows by extending a basis
in the intervening block.

Perform $r$ independent continuations of the \emph{same} $A$,
with $r$ fixed while the sizes grow. Let $C$ be the list of
their choices in the fixed quotient frame at $w$. Given $v,w$
it is independent of $A$, and with $w$ it determines all
the quotient endpoints $z_1,\ldots,z_r$. Let $B_a$ record
failure or, on success, the summand $U$ for continuation $a$.
By subadditivity of conditional entropy and \eqref{fin-upper},
\begin{equation}\label{fin-lowcost}
 \HH(B_1,\ldots,B_r\mid v,w,C)
 \le\sum_{a=1}^r\HH(B_a\mid v,z_a)
 \le r(\log 2+o(n)).
\end{equation}
In contrast, given $v,A$ the successful summands are independent
uniform choices as in \eqref{fin-between}. With probability at least
$1-\delta_r$, $\delta_r\to0$ uniformly in $k$, their intersection
is $J_{j_-}$ and their sum is $J_{j_+}$. In the intervening
quotient, the reductions modulo $\varpi$ are independent uniform
subspaces of a fixed intermediate dimension. With enough trials
they include all the finitely many such subspaces, with probability
tending to one. Hence they span, and their annihilators span
the dual. The same holds over $R_k$ by lifting an invertible
minor in each case.

The list of observations thus recovers $J_j$ except for error
probability $\delta_r$. There are at most $M_{k b_j}$ choices.
The conditional entropy bound for an erroneous reconstruction
and independence of $C$ give
\[
 \HH(J_j\mid v,w)=\HH(J_j\mid v,w,C)
 \le r(\log 2+o(n))+\log 2+\delta_r\log M_{k b_j}.
\]
Divide by $n$, take the size limit and then $r\to\infty$.
Equation \eqref{fin-lower} and monotonicity prove the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fin-sharp}]
Apply Lemma~\ref{faces} to each subsequential limit from
\eqref{fin-mono}--\eqref{fin-inc}. Proposition~\ref{fin-interior} gives the
first property. For the second choose $s$ smaller than every
positive coordinate of $x$. At least one nearest active
index to the left or right exists since $J$ is nonempty.
Lemma~\ref{fin-incidence} gives the required flat decrement there.
All subsequential limits therefore agree. A sequence violating
uniformity on a compact set would have a locally uniformly
convergent subsequence with a different value there.
\end{proof}

\section{A commuting action and concentration}\label{fin-aux}
We use a simple general principle. The cost of comparing the
probabilities of two endpoints can be high in the original
geometry and bounded for an auxiliary averaging operator.

\begin{proposition}\label{fin-hecke}
Suppose a reversible Markov operator $R$ on $X$ commutes with
all $P_\lambda$ and its positive entries are at least $a>0$.
Suppose on frames $Y$ there is a reversible Markov operator
$\mathcal R$ with gap at least $b>0$ such that a transition
$g\to g'$ projects to an allowed $R$-move both from $gK$
to $g'K$ and from $g a_\lambda K$ to $g' a_\lambda K$
for each $\lambda$. These assumptions are uniform in the
quotients. Then for constants $C,c>0$ independent of
$\lambda$ and the quotient,
\[
 \pr(|I_\lambda-h_\lambda|>s)\le C e^{-cs}\qquad(s\ge0).
\]
\end{proposition}
\begin{proof}
The projected chain $R$ is connected by the frame gap. Define
the positive doubly stochastic kernel
\[
 Q=\sum_{j\ge0}2^{-j-1}R^jP_\lambda .
\]
Then $RQ=QR=2Q-P_\lambda\le2Q$ entrywise. Reversibility
and the entry bound imply that changing either argument of
$\log Q$ by one allowed $R$-move costs at most $\log(2/a)$.
Consequently $f(g)=-\log Q(gK,g a_\lambda K)$ changes by at
most $B=2\log(2/a)$ in a frame step.

The gap gives exponential concentration about a median. For
a superlevel set $A$ of probability at most $1/2$, the
stationary flow leaving $A$ is at least $b\pr(A)/2$ by
testing its indicator. Only the bottom strip of width $B$
can leave in one step. Iterating above a median, then applying
the argument to $-f$, gives uniform exponential tails.
Finally $I_\lambda-f=\log(Q/P_\lambda)$ on a sampled pair
is bounded below by $-\log2$ and has exponential moment at
one at most one by the row sum of $Q$. This gives the same
tail assertion for $I_\lambda$ about the median of $f$, and
integration moves the center to $h_\lambda$ at bounded cost.
\end{proof}

\begin{lemma}\label{fin-goodlevel}
In the arithmetic setting of Theorem~\ref{fin-arith}, fix another
finite place $w$ with $E_w=\Q_l$ and $\mathbf G(E_w)=H=\SL_d(\Q_l)$.
Suppose the level is $U_w\times U'$ at $w$ and away from $v,w$
and infinity, where $U'$ is arbitrary open compact and $U_w$
is fixed or principal of any depth in $\SL_d(\Z_l)$. For
torsion-free $\Delta(U_w\times U')$ the conclusion of
Proposition~\ref{fin-hecke} holds uniformly.
\end{lemma}
\begin{proof}
Impose the given level conditions $U'$ away from $v,w$ and
infinity to obtain the arithmetic lattice $\Lambda<G\times H$.
We use the standard arithmetic lattice and compactness theorems
and strong approximation for simply connected groups
\cite{pr,rap}. After restriction of scalars, compactness at infinity excludes a nontrivial split torus over
$\Q$. Strong approximation away from either split place implies
that each projection of $\Lambda$ is dense. More explicitly,
impose the open conditions away from the two places and an
arbitrary nonempty open condition at one of them, leaving the
other place unrestricted. Strong approximation supplies the
rational point. In particular
\[
 \Lambda\backslash(G\times H)/U\simeq \Gamma\backslash G
\]
as probability $G$-spaces, by reducing the $H$ component into
$U$. The $H$ action on the full frame space before quotienting
by $U$ is ergodic, since an $H$-invariant function descends
locally to a function on $G$ invariant by the dense projection
of $\Lambda$.

There is a fixed finite symmetric Kazhdan set $S$ in $H$.
For clarity, use a finite Kazhdan generating set of $\SL_d(\Z)$
in $\SL_d(\Z_l)$ and adjoin a finite set of diagonal generators
of the Cartan lattice and their inverses. Almost invariance
under the first set puts a vector at vanishing distance from
the $\SL_d(\Z_l)$-invariants by property (T) of $\SL_d(\Z)$
and density. Almost invariance under the remaining generators
then gives almost invariance uniformly on compact subsets of
$H$ by the Cartan decomposition. Property (T) of $H$ proves
the claim. We use $d\ge3$ in both assertions \cite{bhv}.

Compress the uniform average over $S$ to the right $U$-invariants
by Haar averaging on both sides. The resulting operator
$\mathcal R$ on $Y$ is reversible and retains a uniform gap
by the preceding paragraph. Its moves commute with the physical
right $G$ action and hence project to the same Hecke operator
$R$ on $X$ at both ends of each lifted spherical step.
In particular $R$ commutes with all spherical kernels.
For $s\in S$ the degree of the double coset is
$[U:U\cap s U s^{-1}]$, bounded for fixed $U$ and also for
$U=U_r=\ker(\SL_d(\Z_l)\to\SL_d(\Z/l^r\Z))$ uniformly in
$r\ge1$. Indeed the intersection contains $U_{r+c_s}$ by
clearing fixed denominators of $s,s^{-1}$ and
$[U_r:U_{r+c_s}]\le l^{d^2 c_s}$. Thus positive transition
probabilities have a uniform lower bound, even after identifying
coincident targets. Apply Proposition~\ref{fin-hecke}.
\end{proof}

\section{From entropy to lifting}
\begin{proof}[Proof of Theorem~\ref{fin-lift} and the exponential-tail variant]
Take a fixed lazy symmetric finitely supported spherical
averaging operator $T$ on $X$ with
$\norm{T}_{L^2_0\to L^2_0}\le1-\delta_0$ uniformly.
Here finite support refers to the set of types. Such an
operator follows by averaging a compact Kazhdan set in $G$
on both sides by $K$, using finitely many $K$ double cosets
meeting the set, symmetrizing and adding holding probability
$1/2$. For a $K$-fixed vector the squared displacement by a
group element is constant on its double coset, which gives
the required gap.

We first start at a uniform vertex of $X$. Choose a dominant
integral $\alpha$ with $\ell(\alpha)=n+O(1)$. Then
$h_\alpha=n-o(n)$ uniformly by Theorem~\ref{fin-sharp}. For a
fixed small $\eta>0$ discard entries of $P_\alpha$ larger
than $e^{\eta n}/N$. Their mean row mass is $o(1)$ since on these entries
$I_\alpha-h_\alpha\le-\eta n/2$ eventually, so \eqref{fin-var}
applies. The mass is $O_\eta(e^{-c_\eta n})$ under
Proposition~\ref{fin-hecke}. In every remaining subprobability
row the density relative to uniform has $L^2$ norm at most
$e^{\eta n/2}$. After $s=\ceil{C_0\eta n}$ steps of $T$,
with $C_0$ fixed sufficiently large in terms of $\delta_0$,
the centered density has norm at most $e^{-\eta n/2}$.
Restoring the discarded mass gives mean row total variation
$o(1)$, exponentially small in $n$ under the exponential bound.
This estimate persists on appending any doubly stochastic kernel.

Now let $\theta$ be any prescribed target with
$\ell(\theta)\ge(1+\eps)\log D$. Here $N$ is a fixed multiple
of $D$ by covolume and torsion freeness of $\Gamma$. Take $\alpha$ by
rounding $n\theta/\ell(\theta)$ within bounded distance in
the dominant lattice, and $\beta$ by rounding
$(1-n/\ell(\theta))\theta$ in the same way. Rounding down
the simple gap coordinates in the $b_i$ basis suffices.
For large $n$ both are dominant. Use the commuting product
\[
 P_\alpha P_\beta T^s=P_\alpha T^s P_\beta .
\]
The right side gives the mixing estimate, while in the left
side the actual displacement in the first two lifted steps
has type within $O(1)$ in mean of $\alpha+\beta$, with a
uniform exponential tail by Lemma~\ref{fin-convolution}. Each
remaining lifted step changes the Cartan vector by at most
a fixed constant, by the exterior-power inequalities applied
also to its inverse. Given any fixed $\tau>0$, take $\eta$
small enough that the last $s$ steps cost at most $\tau n/2$.
Except with exponentially small probability, the final type
is within $\tau n$ of $\theta$, even if
$\norm{\theta}/n$ tends to infinity. Thus all but a proportion
$o(1)$ of uniform ordered pairs in $X^2$ admit such a displacement,
with the stated exponential improvement under the Hecke hypothesis.

The map $\Gamma\backslash\Gamma_0\to X$ by right quotient
by $K$ has fibers of bounded size, at most $|\Gamma_0\cap K|$.
Thus the exceptional proportion can increase only by a fixed
factor on pulling back to pairs of cosets $\Gamma u,\Gamma v$.
A displacement from the first to the second gives a group
element of the form $u^{-1}\alpha'v$ with $\alpha'\in\Gamma$
in the prescribed Cartan double coset. Its inverse $\gamma$
belongs to $\Gamma_0$ and satisfies $(\Gamma u)\gamma^{-1}
=\Gamma v$. Inversion acts on the chamber by reversing and
negating the coordinates. Use for $\theta$ this involution
of the requested $\lambda$, and choose $\tau$ sufficiently
small in terms of $\eps$ and the norm. Since
$\norm{\lambda}\gg n$ this proves the required bound.
Exponential decay in $n$ is a negative power of $D$.
\end{proof}

\section{Removing the condition at the auxiliary place}\label{fin-finitelast}
The cost of passing to a cover is measured by the logarithm of
its degree. We can make this cost an arbitrarily small fraction
of the available logarithmic volume, while making one local
condition principal. The prime will belong to a \emph{fixed}
finite set chosen before the level varies.

\begin{lemma}\label{fin-primechoice}
Let $U_0$ be a compact open level with $r$ specified direct
factors $K_j=\SL_d(\Z_{l_j})$ for distinct odd primes $l_j$.
For any open subgroup $U\le U_0$ of index $A$ there are an
index $j$ and an open subgroup $\widetilde U\le U$ of the form
\[
 \widetilde U=K_j(t)\times U',\qquad
 [U:\widetilde U]\le C A^{d^2/r},
\]
where $K_j(t)$ is the kernel of reduction modulo $l_j^t$ and
$C$ depends only on the specified primes and $d$.
\end{lemma}
\begin{proof}
View $K_j(1)$ as a subgroup in its own coordinate.
It is a normal pro-$l_j$ subgroup of $U_0$. Consequently
$[K_j(1):K_j(1)\cap U]$ is a power of $l_j$ dividing $A$.
Put $a_j=v_{l_j}(A)$. Each element of $K_j(1)$ raised to
$l_j^{a_j}$ belongs to $U$, by the orbit of the identity
coset under its procyclic subgroup. These powers cover
$K_j(1+a_j)$. Indeed for an odd prime the matrix logarithm
and exponential identify $K_j(t)$ with
$l_j^t\mathfrak{sl}_d(\Z_{l_j})$ for $t\ge1$, and taking a
power multiplies the logarithm by that integer.

Since $\sum_j a_j\log l_j\le\log A$, choose $j$ with
$a_j\log l_j\le(\log A)/r$. Take $U'$ to be the intersection
of $U$ with the product of all remaining factors. Then
$K_j(1+a_j)\times U'\le U$ and the index is bounded by
$[K_j:K_j(1+a_j)]\le l_j^{d^2(1+a_j)}$ by projection to the
chosen factor. This proves the claim without requiring
independence between the local conditions defining $U$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fin-arith}]
We may shrink $U_0$ once by a fixed finite index so that
$\Delta_0=\Delta(U_0)$ is torsion-free, for example by imposing
a sufficiently deep principal condition at one additional
place. This preserves commensurability and the stated definition
of congruence. Put $B=\Gamma_0\cap\Delta_0$. The subgroup
$B\cap\Gamma$ equals $B\cap\Delta(U)$ for some open $U\le U_0$
with $[U_0:U]\asymp D$. To see this, take the closure of
$B\cap\Gamma$ in $U_0$. The group $\Delta_0$ is dense by
strong approximation, and $B$ has fixed finite index in it.
The closure of $B$ is thus open. Since $B\cap\Gamma$
contains a relatively open subgroup in the congruence topology,
it is closed and open relative to $B$. The closure has precisely
the desired trace on $B$, and its index in $\overline B$ equals
$[B:B\cap\Gamma]\asymp D$, by density in finite coset spaces.

Choose $r$ large in terms of $\eps$ and $d$. There are $r$
direct factors as in Lemma~\ref{fin-primechoice} at split places
of degree one. Indeed choose rational primes splitting completely
in a fixed finite normal extension over which the field and the
group split, avoiding the finite set of exceptional integral
models and level conditions. This uses the splitting case of
Chebotarev's theorem. At almost all these places the integral
group is the split special linear group. Apply the lemma to
obtain $\widetilde U$ and write
\[
 \Delta'=\Delta(\widetilde U),\quad
 \Gamma'=B\cap\Delta' \le\Gamma .
\]
We have
\[
 [\Delta':\Gamma']\le[\Delta_0:B],\qquad
 D\le D'=[\Gamma_0:\Gamma']\le C D^{1+d^2/r}.
\]
The second bound follows by intersecting the chosen open
subgroups with $B$ and using the first index comparison.

The quotients for $\Delta'$ enjoy the exponential estimate of
Lemma~\ref{fin-goodlevel}, uniformly since the auxiliary places form
a finite set. The same estimate, with changed constants, holds
on the bounded-degree covers for $\Gamma'$. Indeed for a Haar
frame upstairs the information of a spherical step can only
increase upon passing from the projected pair to the actual
pair. If the covering degree is $b$, the probability that this
increase exceeds $s$ is at most $b e^{-s}$. Conditional on a
fixed starting vertex and projected endpoint the increase is
the negative log of the conditional probability of the chosen
endpoint among at most $b$ possibilities. This also bounds
the change of the mean by $\log b$.

Apply Theorem~\ref{fin-lift} with the exponential-tail variant to
$\Gamma'\le\Gamma_0$. Choose $r$ so large that
$(1+\eps/2)(1+d^2/r)<1+\eps$. For all sufficiently large $D$
every target in the theorem is admissible upstairs with slack
$\eps/2$. Uniform pairs of cosets upstairs project to uniform
pairs downstairs. Any successful lift upstairs remains a lift
of the projected pair with the same Cartan vector. Thus the
exceptional proportion downstairs is bounded by the exceptional
proportion upstairs, proving the result.
\end{proof}

\section{Frame spaces and the joint threshold}\label{framefirst}
Let $E$ be a number field and $\mathbf G$ an absolutely almost
simple simply connected $E$-group. Fix a place $v$, put
$F=E_v$, $G=\mathbf G(F)$, and assume
$\operatorname{rank}_F\mathbf G\ge2$. Write $K$ for a good
maximal compact subgroup of $G$. Choose a maximal split torus
and a minimal parabolic $P=ZN$ with $Z$ the centralizer of the
torus. In the Cartan decomposition $G=K Z^+ K$ write
\[
 L(a)=\log\left|\det(\Ad(a)|_{\Lie N})\right|_F,\qquad a\in Z^+.
\]
The absolute value is the module of scalar multiplication.
Thus $L$ measures log volume, including multiplicities.
Write $\mathcal O_r$ for symmetric compact neighborhoods of $1$
of radius $r$ in local analytic coordinates, using congruence
balls at finite places. Fixed constant multiples of the radius
will be immaterial. At a finite place we take $\mathcal O_r\subset K$.

Let $S$ contain $v$ and a finite set of other places, with
all omitted infinite factors compact. Put
\[
 M=\prod_{w\in S\setminus\{v\}}\mathbf G(E_w).
\]
Allow $M$ to be trivial. Let $\Gamma_0<G\times M$ be
commensurable with the image of
$\Delta(U_0)=\{g\in\mathbf G(E):g^{S,\infty}\in U_0\}$, where
$U_0$ is compact open in the finite adeles outside $S$.
The superscript retains the finite components outside $S$.
A congruence subgroup $\Gamma\le\Gamma_0$ contains
$\Gamma_0\cap\Delta(U)$ for some open subgroup $U\le U_0$.
Write $D=[\Gamma_0:\Gamma]$.
We assume throughout that
\begin{equation}\label{dense}
 \text{the projection of }\Gamma_0\cap\Delta(U)
 \text{ to }M\text{ is dense for every open }U\le U_0.
\end{equation}
This is automatic for $\Gamma_0=\Delta(U_0)$ by strong
approximation away from $v$, and for any such commensurable
parent if $M$ has no nontrivial continuous finite quotient.
Indeed the closure has finite index and its normal core
still has finite index. This includes all Archimedean
factors, which are connected, and isotropic simply connected
simple factors at finite places, which are generated by
divisible unipotent groups. The qualification matters for
compact factors at finite places.

Use fixed Haar measures. A transverse target $B$ is a compact
symmetric identity neighborhood in $M$, contained in a fixed
compact set and satisfying
\begin{equation}\label{growth}
 b=|B|,\qquad |B^j|\le A^j b\quad(j\ge1)
\end{equation}
with fixed $A$. Examples include small balls, tubes about a
fixed compact subgroup, and products at different scales.
For $M=\{1\}$ use $b=1$. Put $T=D/b$.

\begin{theorem}[Simultaneous lifting and approximation]\label{main}
Fix $\eps>0$ and a compact region $C\subset M$ of positive
measure. There are $\delta,c>0$ such that as $T\to\infty$ the
following holds uniformly for every $a\in Z^+$ with
\begin{equation}\label{threshold}
 L(a)\ge(1+\eps)\log T.
\end{equation}
Choose $x,y$ independently uniformly in $\Gamma\backslash\Gamma_0$
and $t,s$ independently with normalized Haar law on $C$.
Except with probability $O(T^{-c})$ there exists
$\gamma\in\Gamma_0$ with
\[
 x\gamma=y,\qquad
 \gamma_v\in\mathcal O_{T^{-\delta}}\,a\,\mathcal O_{T^{-\delta}},
 \qquad t^{-1}\gamma_M s\in B.
\]
The same estimate holds with $a$ replaced by $k_1 a k_2$ for
arbitrary prescribed $k_1,k_2\in K$. The constants may depend
on the fixed data and on $\eps,C,A$.
\end{theorem}

When $M$ is trivial, taking inverses gives the optimal lifting
property of Golubev and Kamber \cite[Definition 1.4]{gk} in
this setting. At a finite place the Cartan type is exact.
At infinity the error of the Cartan projection tends to zero
by a power of the index. The result is for typical pairs and
does not give a density bound on the exceptional spectrum.
When $D=1$ the same assertion gives the generic metric
approximation exponent on groups and their quotients by
compact subgroups. We give precise consequences in the last
section.

The threshold has a counting explanation. Lattice points with
transverse component in a fixed compact set and physical
component in $C_1 a C_1$, $C_1$ fixed compact, number
$O(e^{L(a)})$ by packing disjoint small translates, using
the volume bound below. Each one works with probability
$O(b/D)$. Thus for $L(a)\le(1-\eps)\log T$ the success
probability even with fixed physical neighborhoods is
$O(T^{-\eps})$.

\subsection*{Strategy and relation to earlier work}
The spectral density method has given deep results on lifting
and Diophantine approximation. See \cite{gk,ggn,jk,aj,abn} and
the references there. In particular Assing, Blomer and Nelson
\cite{abn} proved spherical density and optimal lifting for
principal congruence subgroups of $\SL_d(\Z)$. The optimal exponent on
the generalized upper half-space for $\SL_d(\Z[1/p])$ is
already known. Here the aim is one argument independent of
the root type, the position in the chamber, and the division
of the available volume between a cover and a metric target.
Sections~\ref{fin-finitefirst}--\ref{fin-finitelast} used
exact endpoint probabilities. On frames, the smoothed densities
below take their place. We verify the two recovery properties
again because tightness for the finite walk gives no control
of cusp excursions or of singular frame directions. The later observation argument in \emph{Information
Costs of Observation and Volume-Threshold Mixing} obtains a finer
window under its frame hypotheses \cite{obs} without the higher-rank factor
theorem. Here the purpose is to give the independent flag argument.

First we show that the mean information of the endpoint of
a thickened sphere attains the smaller of the two log volumes
to leading order. A commuting Hecke walk controls the fluctuations
about this mean. If information were lost below threshold, an
observation of the initial flag would have a non-invariant
limit. A theorem of Bader, Boutonnet and Houdayer \cite{bbh}
would allow prediction of one partial flag. This forces zero
increment of the information loss in one direction. The main
issue is that this direction may be absent from the shape
where the loss occurs. We use repeated independent extensions
and the algebraic geometry of incidence to exclude this.
Finally we use just the slack in \eqref{threshold} for
mixing. This last step gives a power saving from a qualitative
entropy limit.

\section{Geometry of directions}\label{geometry}
We recall the local group facts we use, with the conventions
of \cite{bq}. Write $\mathfrak a$ for the real Cartan space,
$\cl$ for its dominant chamber, and $\kappa:G\to\cl$ for
the Cartan projection. On $Z$ there is an additive projection
$\omega$ defined by log moduli of characters, with compact
kernel and image either all of $\mathfrak a$ or a full lattice.
It is proper. On $Z^+$ it equals $\kappa$. For each simple
relative root choose a positive multiple $e_i$ of its dual
ray realized by a split torus element $a_i$, so
$\alpha_j(e_i)=c_i\mathbf 1_{i=j}$ with $c_i>0$.
Here roots on the Cartan space use logarithms of moduli.
Use these rays as coordinates and put
\[
 a_x=\prod_i a_i^{x_i},\quad x\in\N^l,\qquad
 L(x)=\sum_{\alpha>0}(\dim_F\mathfrak g_\alpha)\alpha(x)
     =\sum_i m_i x_i,\qquad l=\dim\mathfrak a .
\]
We include zero in $\N$. This agrees with $L(a_x)$.
The $a_i$ can be taken from cocharacters at a common scalar.
Every $a\in Z^+$ is $a_x d$ for $x=\floor{\omega(a)}$ and
$d$ in a fixed compact part of $Z$. Elements of $Z$ commute
with all $a_x$.

For a set $J$ of coordinates let $P_J$ be the parabolic
containing $P$ whose Levi centralizes a split one-parameter
subgroup of positive support $J$. Thus $P_\varnothing=G$ and
$P_{\{1,\ldots,l\}}=P$. Put $Q_i=P_{\{i\}}$ and
$\Fl_i=G/Q_i$. We use $G=KP$ and compactness of the flag
spaces. All distances on compact analytic manifolds below
can be computed in finite systems of smooth local charts.
We use the ordinary absolute value on $\C$ for distances.

\begin{lemma}\label{weights}
There are representations $V_i$ with lines $Fv_i$ of
stabilizer $Q_i$ and top restricted weights $\chi_i$ forming
a basis of $\mathfrak a^*$. On the ray $e_i$ the top space
is just this line and the log modulus gap grows linearly.
For fixed operator norms, with the complex norm squared if
necessary to express log moduli,
\[
 \log\norm{g|_{V_i}}=\chi_i(\kappa(g))+O(1).
\]
In particular multiplication on either side by an element of
a fixed compact set changes $\kappa$ by $O(1)$.
\end{lemma}
\begin{proof}
In the adjoint representation take the top exterior line
of the Lie algebra of the unipotent radical of $Q_i$.
Its stabilizer is $Q_i$, since the radical is recovered
from the line and is self-normalized up to its parabolic.
Take for $V_i$ the submodule generated by this line.
The weight $\chi_i$ is the sum with multiplicities of the
positive roots involving $i$. It is fixed by the other
simple reflections and nonzero on $e_i$, so is a positive
multiple of the corresponding fundamental weight. The
opposite unipotent applied to the line spans $V_i$, by
density of the open cell and $P$-stability of the line.
Thus all other weights are obtained by lowering. On $e_i$
the exterior power uses precisely all strictly expanding
spaces, giving the simple top. The estimate follows first
on $a_x$ by the weight decomposition and then on $G$ by
compact factors. At infinity one may take $K$-invariant
inner products with the split torus in its positive real
part self-adjoint \cite{bq}. The formula is then exact,
and multiplying by elements of $\mathcal O_r$ changes
$\kappa$ by $O(r)$, by the norm bounds in both directions.
\end{proof}

\begin{lemma}[Angular cells]\label{caps}
For any fixed compact identity neighborhood $C_0$ in $G$,
the cap
\[
 \{k'\in K:a_x^{-1}k^{-1}k'a_x\in C_0\}
\]
has Haar probability comparable to $e^{-L(x)}$, uniformly
in $k,x$. There is a finite measurable partition of $K$
with centers $k_u$ and labels $u=U_x(k)$ such that
\begin{enumerate}
\item each cell has probability comparable to $e^{-L(x)}$
and $a_x^{-1}k_u^{-1}k a_x$ is bounded on it,
\item every cap for a fixed compact set meets boundedly
many cells.
\end{enumerate}
For $x=t e_i$, membership in such a cap implies
$d(kQ_i,k'Q_i)\le C e^{-c t}$. Conversely distance at most
$c' e^{-C't}$ implies membership in a fixed enlarged cap.
\end{lemma}
\begin{proof}
Near $1$ write $k=n^- p$ in the open cell for the minimal
parabolic, $n^-$ opposite unipotent, $p\in P$. Projection
onto $n^-$ is a submersion on $K$ by Iwasawa decomposition.
The conjugate $a_x^{-1}p a_x$ stays bounded, and stays close
to $1$ uniformly for $p$ close to $1$. Thus boundedness of
$a_x^{-1}k a_x$ forces each coordinate of $\log n^-$ in
the $-\alpha$ space to be bounded after multiplication by
$\alpha(a_x)$. Here the unipotent logarithm is polynomial.
Conversely sufficiently small boxes in these rescaled
coordinates and a small chart give the lower estimate.
The volume factor is exactly $e^{-L(x)}$ by change of
variables. For the upper estimate cover $K$ by finitely
many translates of a small chart and compare in each
occupied chart to one member of the cap. Relative elements
are near $1$ and their conjugates belong to $C_0^{-1}C_0$.
This proves the two bounds.

Take a maximal disjoint family of translates of a small
open cap. A fixed enlargement covers $K$, by maximality.
Keep the disjoint cores and assign remaining points measurably
to enlarged caps containing them. Disjointness and the upper
bound for further fixed enlargements give the list bound.

In the representation of Lemma~\ref{weights} put
$k^{-1}k'=a_x d a_x^{-1}$ with $d$ bounded. On applying
this to $v_i$ all components other than the top are
$O(e^{-ct})$ by the gap. The norm is bounded below by
compactness of $K$. The projective orbit is a smooth
embedding in characteristic zero, giving the distance
bound. Conversely by local sections of $K\to\Fl_i$,
$k^{-1}k'$ is a product of an element within $O(d(kQ_i,k'Q_i))$
of $1$ and an element of $K\cap Q_i$. The latter stays
bounded under conjugation by $a_x^{-1}$, and the former
does also for $C'$ large by the exponential bound on
$\Ad(a_x^{-1})$ in local exponential coordinates.
\end{proof}

In particular $|C_1 a_x C_1|=O_{C_1}(e^{L(x)})$ for compact
$C_1$. Indeed $C_1\subset K C_P$ with $C_P\subset P$ compact,
and $a_x^{-1} C_P a_x$ is bounded, so the set is covered
by $O(e^{L(x)})$ translates of a fixed compact set.

Fix a probability density on $G$, smooth (locally constant at
finite places), bounded and supported in a small compact
identity neighborhood. Write $U$ for a variable of this law.
We can and will take this neighborhood as small as needed
for the finitely many incidence constructions in
Section~\ref{walls}. Let $\sigma_x$ be the law of $k a_x U$
for independent $k$ Haar in $K$ and $U$.

\begin{lemma}\label{steps}
The density of $\sigma_x$ is at most $C e^{-L(x)}$.
The same holds if the final noise $U$ has any uniformly
bounded density on a fixed compact set. For the product of
two or three independent steps of shapes $x_j$, the Cartan
projection differs from $\sum_j x_j$ by a variable with
uniformly bounded first moment. This holds also before
the last noise is applied.
\end{lemma}
\begin{proof}
For the density bound, all $k$ which can contribute at a
point lie in one cap, so use Lemma~\ref{caps}. For two steps
write the middle factor as $u=U k'$. Its density is bounded
on a compact set. In $V_i$ the operator norm of $a_x u a_y$
is at most a constant times $\exp\chi_i(x+y)$ in modulus
conventions, and at least a constant times this quantity
times $|v_i^* u v_i|_F$. Here $v_i^*$ is the coefficient
functional on the top weight line in a weight basis. The
regular function inside the absolute value is nonzero at
$1$. Its log modulus is locally integrable on $G$.

For detail, in any analytic chart a nonzero regular function
on this connected algebraic group cannot vanish on an open
set, by Zariski density of open sets. At a zero choose a
direction where the first nonzero homogeneous Taylor term
does not vanish. In a sufficiently small box the divided
difference of that order $d$ along this direction has absolute
value bounded below, by its convergent power series (use
real coordinates at infinity). Hence a one-dimensional
sublevel set of absolute value $\le u$ cannot contain $d+1$
points separated by more than $C u^{1/d}$, by the formula
for divided differences. Cover by at most $d$ balls and
integrate over the other coordinates. A finite cover gives
log integrability on compact sets. This proves the asserted
moment bound since the weights span. In a third step
condition on the product before the second final noise,
use its Cartan decomposition with a bounded $Z$ remainder,
and repeat. Left and right bounded factors cost $O(1)$.
\end{proof}

\section{Smoothed probabilities on frames}\label{frames}
We first treat a family of finite covers of a fixed
finite-volume quotient of $G\times M$. Denote the frame
space by $Y$ and its unnormalized invariant measure by
$dy$, induced by product Haar measure divided by $b$.
Put
\[
 n=\log |Y|,\qquad d\mu(y)=e^{-n}dy.
\]
The law of a starting frame is always $\mu$. We take
$n\to\infty$ and may vary $B$ as in \eqref{growth}.
Assume for now the following two properties.
\begin{enumerate}
\item The $G$-action on each $Y$ is ergodic.
\item There is a reversible Markov kernel $R$ on $Y$,
equivariant for all right translations by $G\times M$,
whose transition laws are purely atomic, with atoms of mass at least $p_0>0$ whenever
positive and a spectral gap at least $\eta_0>0$ on $L^2(\mu)$.
The two constants are uniform.
\end{enumerate}
We allow a finite list of fixed bases. The arithmetic
construction and transfer to other levels are in
Section~\ref{arithmetic}.

Let $P_x$ denote the transition on $Y$ given by right
multiplication by $(k a_x U,b_1)$, $b_1$ independent uniform
in $B$. We use $P_x(v,w)$ for its density relative to $dw$.
All right convolution kernels preserve $\mu$. Set
\begin{equation}\label{info}
 I_x=-\log P_x(v,w),\qquad h_x=\E I_x,\qquad D_x=L(x)-h_x,
 \quad v\sim\mu,\ w\sim P_x(v,\cdot).
\end{equation}
These are differential entropies with the specified volume
normalization. In products we suppress identity components.

\subsection{Comparison kernels}
Use on $G$ the probability density proportional to
$\exp(-H\norm{\kappa(g)})$ for $H$ large. It is integrable
by the volume bound and rounding to the integer chamber.
Its log changes by $O(1+\norm{\kappa(h)})$ on left or right
multiplication by $h$, by the operator norm estimates of
Lemma~\ref{weights} applied also to inverses. On $M$ use
the density relative to Haar divided by $b$ proportional to
$e^{-H j(u)}$, where $j(u)=\min\{j\ge1:u\in B^j\}$, infinite
off the subgroup generated by $B$. Its normalizer is bounded
above and below by \eqref{growth}. The density changes by a
bounded factor under multiplication on either side by $B$,
including simultaneous zeros. Call the product law $\psi$,
and let $\Psi$ be its transition. Define
\begin{equation}\label{smooth}
 S_x=\Psi P_x\Psi,\qquad
 Q_x=\sum_{j\ge0}2^{-j-1}R^j S_x,\qquad
 J_x(v)=-\log Q_x(v,v a_x).
\end{equation}

\begin{lemma}\label{compare}
The densities $Q_x$ have the following properties.
\begin{enumerate}
\item Moving either argument by right multiplication by
$(h,u)$ with $u\in B^j$ changes the density by a factor
between $\exp(\pm C(1+\norm{\kappa(h)}+j))$.
\item The lifted density of $S_x$ on $G\times M$, relative
to product Haar divided by $b$, is at least
$c e^{-L(x)}$ on $(C_1 a_x C_1)\times B^j$ for each fixed
compact $C_1$ and fixed $j$, with $c>0$ depending on them.
In particular $P_x\le C Q_x$ on $Y$.
\item $J_x$ is finite and changes by at most a uniform
constant on almost every $R$-move.
\end{enumerate}
\end{lemma}
\begin{proof}
The first assertion follows for $S_x$ by changing the outer
noise on the appropriate side, then for $Q_x$ by equivariance.
For the second, in the density
formula for $\psi_G * \sigma_x * \psi_G$ at $a_x$, integrate
the left noise $h$ over a fixed neighborhood of $1$ and
choose $k$ so $a_x^{-1}k^{-1}h^{-1}a_x$ is bounded.
Write $h^{-1}=k_0 p$ with $p$ bounded in $P$ and take a
cap at $k_0$. The right noise density is then bounded below.
In $M$ take the first noise in $B$ and bound the last
density below on $B^{j+2}$. Multiplication by compact factors
costs a bounded factor. Periodize over the lattice and use
Lemma~\ref{steps} and the term $S_x/2$ in $Q_x$.

For clarity, use actual periodized densities for $S_x$ and
the displayed nonnegative series for $Q_x$. They are finite
everywhere by local multiplicative comparison in the second
argument, positive volume of neighborhoods and the row sum
one. The lower bound at $(v,v a_x)$ gives positivity there.
We have $R Q_x=Q_x R=2Q_x-S_x\le 2Q_x$ as operators.
For a move $v\to v'$ the row identity bounds
$Q_x(v',w)$ by $(2/p_0) Q_x(v,w)$ pointwise. Reversibility
gives the same bound in the second argument almost everywhere
by the column identity. To use it on a graph of measure
zero, fix a typical move $w\to w'$ and compare as functions
of the first argument. The inequality holds for almost
every first argument, so the first assertion extends it to
all such arguments with a uniform additional factor.
Reversibility supplies the opposite comparison too. A
stationary move $v\to v'$ gives a stationary move
$v a_x\to v'a_x$. Combining proves the last assertion.
\end{proof}

\begin{proposition}[Concentration]\label{concent}
There are uniform constants $c,C>0$ with
\begin{equation}\label{tails}
 \pr(|J_x-h_x|>s)+\pr(|I_x-h_x|>s)\le C e^{-cs}\quad(s\ge0).
\end{equation}
Also $h_0=O(1)$ and $h_x\le\min(n,L(x)+C)$.
\end{proposition}
\begin{proof}
For any set of probability at most $1/2$ the stationary
flow out of it is at least $\eta_0/2$ times its probability,
by testing the gap on its indicator. For a strict superlevel
set of $J_x$ above a median, only a strip of fixed width
can leave by Lemma~\ref{compare}. Iterating gives exponential
upper tails around the median. Apply the same to $-J_x$.
On the sampled pair, $-\log Q_x(v,w)$ differs from $J_x(vk)$
by $O(1)$ by the first assertion of that lemma, and $vk$
is Haar. Moreover
\[
 I_x+\log Q_x(v,w)=\log(Q_x/P_x)(v,w)
\]
is bounded below and has exponential moment at one at most
one, by the row sum. This proves integrability and both
tails after shifting the center to $h_x$ at bounded cost.

The upper entropy bound follows from total volume and from
the volume of the lifted support, at most $C e^{L(x)}$ in
the scaled measure. To bound $h_0$ below, restrict $v$ to
the inverse image of a fixed compact subset of positive
measure of the base quotient. On any such row $P_0$ is
bounded by a constant. In fact the lifted density is bounded
in scaled measure and supported on a fixed compact set.
The multiplicity of the projection of this translate is
bounded already on the base, by discreteness and compact
representatives. The lower bound now follows from the
positive probability of $I_0\ge-C$ and \eqref{tails}.
\end{proof}

\subsection{Products and comparisons}
We record two uses of likelihoods. If a lifted step has
density at most $C e^{-L(z)}$ supported on
$(C_1 a_z C_1)\times B^j$, its projection from any frame is
dominated by
\begin{equation}\label{dom}
 \exp(C'(1+\norm{x-z}))\,Q_x
\end{equation}
for fixed $C,C_1,j$. This follows from the lower bound for
$S_x$ and left or right comparison on the group before
periodization, moving $a_x$ to $a_z$ at the indicated cost.
Also for $v$ Haar and a step $(k a_z d,u)$ independent of
$v$ with $k\in K$, $d$ bounded and $u\in B^j$,
\begin{equation}\label{cross}
 \E[-\log Q_x(v,v(k a_z d,u))]
   =h_x+O(1+\norm{x-z}).
\end{equation}
This follows by comparing with $J_x(vk)$, and holds even
for deterministic choices. If a conditional endpoint density
$p$ is bounded above by $e^a q$ for a probability density
$q$, then
\begin{equation}\label{KL}
 \E_p[-\log q]-a\le \HH(p)\le \E_p[-\log q].
\end{equation}
Here $\HH(p)$ uses the indicated scaled volume. The upper
bound always holds when the cross entropy is finite, by
nonnegativity of relative entropy. These inequalities will
also be used conditionally and then averaged.

\begin{lemma}\label{products}
We have $|h_x-h_z|\le C(1+\norm{x-z})$. For two or three
independent successive steps the mean row entropy is
$h_{\sum x_j}+O(1)$ uniformly in the shapes.
\end{lemma}
\begin{proof}
The first follows from \eqref{dom}--\eqref{KL}. For the
second put $x=\sum x_j$. Before the last $G$ noise, the
product in $G$ has left $K$-invariant law. Round its Cartan
projection down to $z$. Conditional on $z$, it can be written
as $k a_z d$ with $d$ bounded and $k$ fresh Haar, by inserting
an independent left Haar rotation after measurable Cartan
decomposition. The final noise gives the required density
bound of Lemma~\ref{steps}. In $M$ the convolved density
is at most one in the scaled measure and supported in $B^3$.
Use \eqref{dom}--\eqref{KL} conditionally on $z$ for the
lower bound, since mixing densities increases entropy.
For the upper bound use cross entropy against $Q_x$ for
the whole product. In both estimates $\E\norm{x-z}=O(1)$
by Lemma~\ref{steps}.
\end{proof}

\begin{lemma}\label{diff}
For every $x,y,z\in\N^l$,
\[
 D_{x+y+z}-D_{x+z}\ge D_{x+y}-D_x-C.
\]
Along any sequence there is a subsequence on which
$n^{-1}D_{\floor{nx}}$ converges locally uniformly on $\cl$
to a Lipschitz function $D_*(x)$. Put $H_*(x)=L(x)-D_*(x)$.
Then $D_*(0)=0$, $D_*\ge0$, $D_*$ has increasing differences
and is separately convex. Both $D_*$ and $H_*$ are
coordinatewise nondecreasing and $H_*\le\min(L,1)$.
\end{lemma}
\begin{proof}
Take a stationary Markov chain of four frames with successive
kernels $P_y,P_x,P_z$. Conditional data processing gives
\begin{align*}
 \HH(X_3\mid X_0)-\HH(X_3\mid X_1)
 &=\I(X_1;X_3\mid X_0)\\
 &\le\I(X_1;X_2\mid X_0)
 =\HH(X_2\mid X_0)-\HH(X_2\mid X_1).
\end{align*}
All differential entropies are finite by Lemma~\ref{products}.
Apply that lemma and cancel the linear terms. It also gives
compactness by interpolation. The bounds in
Proposition~\ref{concent} and passage to the limit give the
stated inequalities and exact increasing differences.
Midpoint convexity along rays gives separate convexity.
For any $y\ge0$, $D_*(x+y)-D_*(x)\ge D_*(y)-D_*(0)\ge0$.
The monotonicity of $H_*$ follows from entropy increase of
a row under a volume-preserving Markov kernel and
Lemma~\ref{products}.
\end{proof}

\section{An observation at a regular shape}\label{interior}
Fix any limit in Lemma~\ref{diff}. The key fact in the
interior is the following.

\begin{proposition}\label{regular}
If $x_i>0$ for every $i$ and $H_*(x)<1$, then for some $i$
\[
 D_*(x)=D_*(x-x_i e_i).
\]
\end{proposition}

\subsection{The limiting experiment}
Let $\FF=G/P$ and $\nu$ its $K$-invariant probability.
Choose $m\in Z$ by normalized Haar measure on
\[
 \{m:\norm{\omega(m)-nx}_\infty\le\sqrt n\}.
\]
The entire compact fiber is included. This law changes by
$o(1)$ in total variation under any bounded left translation
in $Z$, uniformly on fixed compact sets. Indeed the projected
Haar law is uniform on the box in a vector space or full
lattice. Independently sample $v\sim\mu$, $k$ Haar in $K$,
$U$ as before and $b_1$ uniform in $B$. Set
\[
 w=v(k m U,b_1),\qquad \xi=kP,\qquad
 q_v(w)\,dw=\mathcal L(w\mid v),\qquad
 z(v,w)=\mathcal L(\xi\mid v,w).
\]
The observation $z$ lies in the compact metrizable space
$\mathcal Z=\Prob(\FF)$ with its weak topology. Write
$\rho_h=d(h_*\nu)/d\nu$. This is a positive jointly continuous
function on $G\times\FF$ by the smooth positive densities
in flag charts. There is a continuous action
\begin{equation}\label{action}
 T_h z=\frac{h_*(\rho_{h^{-1}}z)}{z(\rho_{h^{-1}})}
\end{equation}
by the density cocycle. Pass to a subsequence on which the
laws of $z$ converge to $\zeta$.

\begin{lemma}\label{rnlemma}
The limit has
\begin{equation}\label{rn}
 (T_h)_*\zeta=z(\rho_h)\,\zeta\qquad(h\in G).
\end{equation}
If $H_*(x)<1$ it is not invariant.
\end{lemma}
\begin{proof}
For the experiment at $v h$ write $h k=k' d u$ by Iwasawa
with $k'\in K$, $d\in Z$, $u\in N$ bounded for fixed $h$.
Then $m^{-1}u m\to1$ uniformly, since all the simple gaps
tend to infinity. Absorbing this factor into $U$ changes
the joint distribution by $o(1)$ in total variation by
$L^1$ continuity of translations. Replacing $d m$ by $m$
costs $o(1)$ as well. Choose $k'$ as a fixed measurable
section of the new flag $h kP$, and make the identical
section choice at $h=1$. The latter also has the same
vanishing errors. Thus the joint law of $(w,\xi)$ at $v h$
is within $o(1)$ of that at $v$ tilted by $\rho_h(\xi)$
and then sending $\xi$ to $h^{-1}\xi$. In particular
\begin{align}
 \int |q_{v h}(w)-q_v(w)z(v,w)(\rho_h)|\,dw&=o(1),\label{marg}\\
 \int q_{v h}(w)
 \norm{z(v h,w)-T_{h^{-1}}z(v,w)}_{\TV}\,dw&=o(1).\label{post}
\end{align}
The second bound follows by adding the first discrepancy
to the joint one. Average continuous tests on $\mathcal Z$
and use Haar invariance of $v$. In the limit
$\zeta=(T_{h^{-1}})_*(z(\rho_h)\zeta)$ as claimed.

If $\zeta$ were invariant then $z(\rho_h)=1$ almost surely
for each $h$. By \eqref{marg} and weak convergence the unit
vectors $f(v,w)=\sqrt{q_v(w)}$ in $L^2(d\mu(v)\,dw)$ would
be asymptotically invariant under each right translation
by $G$ in the first variable. This is uniform on compact
sets. Indeed integrate squared displacements over a
relatively compact open neighborhood $O$ and its translates
by the compact set, using dominated convergence on their
bounded union. For each $h$ in the set bound its displacement
by the sum of those at $h u$ and $u$ and average over $u\in O$.
Property (T) \cite{bhv} and ergodicity now put $f$ at
vanishing distance from functions of $w$ alone.
Since $\int q_v(w)d\mu(v)=e^{-n}$, the reverse triangle
inequality in each $w$-fiber gives
$\norm{f-e^{-n/2}}_2=o(1)$. The mean row total variation
to $\mu$ tends to zero.

In fact if $H_*(x)<1$ choose $\theta>0$ with
$H_*(x)<1-2\theta$. Each possible
$y=\floor{\omega(m)}$ has $h_y<(1-2\theta)n$ for all large
sizes. There are polynomially many $y$. For fixed $v$ the
union over these $y$ of
$\{w:Q_y(v,w)\ge e^{-(1-\theta)n}\}$ has $\mu$-measure
at most a polynomial times $e^{-\theta n}$.
Yet it captures the sampled pair with probability tending
to one by comparison to $J_y(vk)$ and \eqref{tails},
since $m=a_y d$ with $d$ bounded. This is a contradiction.
\end{proof}

\begin{lemma}\label{prediction}
If $H_*(x)<1$, for some $i$ there is positive
$\zeta$-probability that the image of $z$ on $\Fl_i$ is
a point mass.
\end{lemma}
\begin{proof}
The probabilities on $\mathcal Z$ satisfying \eqref{rn}
form a compact convex metrizable set. Its extreme points
are ergodic, since restriction to an invariant event and
normalization preserve the identity. By the Choquet theorem
and Lemma~\ref{rnlemma}, a positive proportion of extreme
components of $\zeta$ are non-invariant.

Let $\lambda$ be such an extreme point. Under the joint
law $\lambda(dz)z(d\xi)$ the flag marginal is $\nu$ by
$K$-invariance. The conditional expectation
\[
 E:L^\infty(\mathcal Z,\lambda)\longrightarrow L^\infty(\FF,\nu),
 \qquad E\phi(\xi)=\E[\phi(z)\mid\xi]
\]
is faithful, normal, unital and completely positive. It is
$G$-equivariant. Indeed the diagonal pushforward by
$(T_h,h)$ multiplies the joint density by $\rho_h(\xi)$
at the new flag. This follows since $h_*z$ has density
$\rho_h/(T_hz)(\rho_h)$ relative to $T_hz$ and \eqref{rn}
supplies the denominator. The action is a nonsingular
measurable action on a standard probability space.

If $E$ has constant image the variables are independent,
hence $z=\nu$ almost surely, contrary to non-invariance.
Theorem C of \cite{bbh} therefore gives an equivariant
normal embedding of $L^\infty(G/Q)$ into the source for
a proper parabolic $Q\supset P$, on which $E$ is canonical
pullback. Choose $i$ with $Q\subseteq Q_i$. A countable
separating family of indicators on $\Fl_i$ then has values
determined by $z$ almost surely, since the conditional
expectations of their embedded indicators are zero or one.
This proves the assertion for $\lambda$. The point-mass
events are closed, so taking the barycenter and then the
finite union over $i$ proves the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{regular}]
Fix the index in Lemma~\ref{prediction} and write $p>0$
for the probability there. For each fixed integer $t\ge1$
we can guess from $(v,w)$ a ball in $\Fl_i$ of radius
$r_t=c'e^{-C't}/3$ containing $kQ_i$ with probability at
least $p/2$ for all large sizes. Indeed use a finite cover
by half-radius balls and continuous functions supported
in the corresponding radius-$r_t$ balls, one on the
smaller balls. The maximum of their integrals against
the projected $z$ is continuous and equals one on the
point-mass event. Take a maximizing center measurably.
Use $c',C'$ from Lemma~\ref{caps}.

Reveal $m$ too. With probability at least $p/4$ the guess
is correct and the conditional probability of the guessed
ball given $v,w,m$ is at least $p/4$. In fact a correct
guess on the complementary low-probability event has mass
at most $p/4$. Put $y=\floor{\omega(m)}$ and $\beta=t e_i$,
so $y\ge\beta$ for large sizes. Write $p_m(v,w)$ for the
conditional endpoint density for this $m$. In the density
restricted to the guessed ball all contributing rotations
$k'$ lie in an enlarged $\beta$-cap at the actual $k$ on
the success event. This uses the converse in
Lemma~\ref{caps}. Before projection, the restricted density
is bounded by $C e^{-L(y)}$ by Lemma~\ref{steps} and is
supported, relative to $k a_\beta$, in
$C_1 a_{y-\beta} C_1\times B$ with $C_1$ fixed. The
comparison of Lemma~\ref{compare}, followed by projection,
gives on the event
\[
 (p/4)p_m(v,w)
 \le C e^{-L(\beta)} Q_{y-\beta}(v k a_\beta,w).
\]
One can first apply the restricted density estimate for
each of the finitely many balls with a fixed rotation over
its center, then move to the actual intermediate frame by
bounded comparison. This avoids any choice of versions
depending on the sample.

Conditionally on each $m$, $-\log p_m(v,w)$ is within
$O_p(1)$ of $h_y$ except with probability less than $p/16$.
Indeed $p_m\le C Q_y$ and the log likelihood argument of
Proposition~\ref{concent} applies with $J_y(vk)$.
Likewise $-\log Q_{y-\beta}(v k a_\beta,w)$ is within
$O_p(1)$ of $h_{y-\beta}$ except with probability less
than $p/16$, by comparison with $J_{y-\beta}(v k a_\beta)$.
Both frames are Haar for fixed $m$. Intersecting shows that
for every fixed $t$ and all sufficiently large sizes there
exists $y=nx+O(\sqrt n)$ with
\begin{equation}\label{increment}
 D_y-D_{y-t e_i}\le C_p .
\end{equation}
The constant is independent of $t$.

If the conclusion failed, continuity would give
$u,u+s e_i$ strictly below $x$ in every coordinate with
$D_*(u+s e_i)-D_*(u)>0$. Telescope from $\floor{nu}$
over $\floor{ns/t}$ increments of $t e_i$. For large
sizes their sum is at least $c n$ with $c>0$ fixed. Each
increment is at most $C_p+C$ by Lemma~\ref{diff} and
\eqref{increment}, since its base is below $y-t e_i$.
Choose $t$ sufficiently large and fixed to obtain a
contradiction.
\end{proof}

\section{Recovering an active direction on a wall}\label{walls}
The index predicted in Section~\ref{interior} need not
belong to the support of a limiting singular shape. We
first give the geometric recovery used in that case.

\begin{lemma}[Incidence]\label{incidence}
Let $\varnothing\ne J\subset\{1,\ldots,l\}$ and $i\notin J$.
There exist $j\in J$, an integer $d\ge1$ and finitely many
$h_1,\ldots,h_q\in K\cap P_J$ with the following property.
Given $k\in K$ and $z_a$ in sufficiently small fixed
neighborhoods of $h_a Q_i$ in $P_J Q_i/Q_i$, the points
$k z_a$ determine $k Q_j$. Perturbing all the points in
$\Fl_i$ by at most $\delta$ allows recovery to within
$C\delta$ for small $\delta$, uniformly in the choices.
\end{lemma}
\begin{proof}
Use the projective realization of $\Fl_i$ in $V_i$.
Over the algebraic closure, the orbit of the base point
under the algebraic parabolic $\mathbf P_J$ is closed,
since the stabilizer contains a Borel subgroup of
$\mathbf G$ in $\mathbf P_J$. It is a proper subvariety
of $\mathbf G/\mathbf Q_i$. Indeed the negative of a
highest relative root involves every simple coordinate
by irreducibility. Its root space is missing from both
parabolic Lie algebras and hence from their sum, so the
orbit has strictly smaller tangent dimension. The rational
orbit $P_J Q_i/Q_i$ is Zariski dense in this subvariety
and equals $(K\cap P_J)Q_i/Q_i$ by $G=KP$.

In a sufficiently high Veronese degree $d$ the projective
span of this orbit cuts it out on the embedded variety.
Indeed choose homogeneous generators of its ideal and
multiply the lower degrees by all monomials up to degree
$d$, using those of complementary degree. Their common
zero set is unchanged, and the degree-$d$ equations are
linear on the Veronese image. Let $W$ be the underlying
linear span in $\operatorname{Sym}^d V_i$. Its algebraic
stabilizer is proper and contains $\mathbf P_J$, hence is
a standard parabolic $\mathbf P_{J'}$ for nonempty
$J'\subseteq J$. Choose $j\in J'$.

Choose the $h_a$ so their Veronese lines form a basis of
$W$. This basis property persists for a fixed sufficiently
small perturbation inside the orbit, with bounded local
condition numbers. Perturbing the resulting points in the
ambient flag space by $\delta$ now gives their transformed
span $kW$ up to $O(\delta)$, by the nonvanishing minors,
compactness of $K$ and smoothness of the Veronese map.
The orbit map $G/P_{J'}\to\operatorname{Gr}_{\dim W}
(\operatorname{Sym}^d V_i)$ is a smooth embedding in
characteristic zero. Approximate the recovered span by
a closest orbit point and use its locally Lipschitz inverse
and projection to $\Fl_j$. A measurable choice within twice
the allowed error suffices and follows from finite nets.
\end{proof}

\begin{lemma}\label{propagate}
Let $x$ have nonempty support $J$, $i\notin J$, and suppose
for some $s>0$ that
\begin{equation}\label{gain}
 D_*(x+s e_i)=D_*(x).
\end{equation}
For some $j\in J$ and $0<s'<x_j$ one has
$D_*(x)=D_*(x-s'e_j)$.
\end{lemma}
\begin{proof}
Write $\alpha=\floor{nx}$, $\beta=\floor{ns}e_i$,
and choose $j$ from Lemma~\ref{incidence}. Take a Haar
frame $v$ and a step
\[
 w=v(k a_\alpha U,b_1).
\]
The label $A=U_{\beta'}(k)$ for $\beta'=\floor{ns'}e_j$
uses the partition of Lemma~\ref{caps}, with $s'>0$
sufficiently small to be chosen. We use discrete entropy
for labels and scaled volume entropy for frames.

\smallskip\noindent\emph{The cost of an old label.}
We have
\begin{equation}\label{cost}
 \HH(A\mid v,w)\ge D_\alpha-D_{\alpha-\beta'}-O(1).
\end{equation}
Indeed $\HH(A\mid v)=L(\beta')+O(1)$. Given $A$ the
lifted density from $v k_A a_{\beta'}$, with $k_A$ the
cell center, is bounded by $C e^{-L(\alpha-\beta')}$ by
dividing the original bound by the cell probability. Its
support is in $C_1 a_{\alpha-\beta'} C_1\times B$ by
the cap condition. Hence the conditional density is
dominated by $C Q_{\alpha-\beta'}$ from that intermediate
frame. The averaged cross entropy against this kernel is
$h_{\alpha-\beta'}+O(1)$ by moving to $v k a_{\beta'}$
and using Lemma~\ref{compare} and \eqref{tails}. This
actual frame is Haar. Thus
$\HH(w\mid v,A)\ge h_{\alpha-\beta'}-O(1)$ and the chain
rule proves \eqref{cost}.

\smallskip\noindent\emph{Continuations.}
Make a fresh independent choice $(k',U',b_2)$ for a step
of shape $\beta$ and put
$z=w(k'a_\beta U',b_2)$. Call this a success of type $a$
if $U k'$ belongs to a small neighborhood of $h_a$ as
in Lemma~\ref{incidence}. Take disjoint neighborhoods.
Each type has probability at least $p_1>0$ conditionally
on the entire old choice, by taking the support of $U$
sufficiently small around $1$. There are only finitely
many pairs $J,i$ to accommodate.

On such a neighborhood use the parabolic open cell
\[
 U k'=n^- m u,\qquad
 n^-\in N_J^-,\quad m\in Z_J,\quad u\in N_J,
\]
where $Z_J$ is the standard Levi of $P_J$ and $N_J^\pm$
are the two radicals. Here $N_J=N_J^+$. The factors are
bounded. At $h_a$ the opposite factor is trivial and
$m Q_i=h_a Q_i$, since $N_J\subset P\subset Q_i$.
Shrink neighborhoods so $m Q_i$ lies in the prescribed
relative neighborhood. Now $m$ commutes with $a_\alpha$
and $a_\alpha n^- a_\alpha^{-1}$ is within $O(e^{-c_x n})$
of $1$. Decompose
\[
 (a_\alpha n^- a_\alpha^{-1})m=\widetilde k p,\qquad
 \widetilde k\in K,\quad p\in P
\]
with bounded $p$. Because positive unipotents are contracted
by backwards conjugation,
\begin{equation}\label{extension}
 a_\alpha U k' a_\beta
   =\widetilde k a_{\alpha+\beta} d,\qquad
 d=(a_{\alpha+\beta}^{-1}p a_{\alpha+\beta})
        (a_\beta^{-1}u a_\beta)
\end{equation}
with $d$ bounded, and
$d_{\Fl_i}(\widetilde k Q_i,m Q_i)=O(e^{-c_x n})$.

\smallskip\noindent\emph{The cost of a new label.}
On success of type $a$ send $F=U_\beta(k\widetilde k)$.
We claim
\begin{equation}\label{cheap}
 \HH(F\mid v,z,\text{type }a)
 \le L(\beta)+h_\alpha-h_{\alpha+\beta}+O(1)=o(n).
\end{equation}
Indeed, condition on type $a$. The starting frame is
still Haar and $k$ is still independent Haar. By
\eqref{extension}, Lemma~\ref{steps} with the last noise
$U'$ and the density bound for $b_1 b_2$, the lifted step
to $z$ has density at most $C e^{-L(\alpha+\beta)}$
on $K a_{\alpha+\beta} C_1\times B^2$.
The comparison \eqref{dom}--\eqref{KL} gives
$\HH(z\mid v,\text{type }a)\ge h_{\alpha+\beta}-O(1)$.
Given the label, test the conditional density against
$Q_\alpha$ from $v k_F a_\beta$. The cap condition and
\eqref{extension} move this frame to $v k\widetilde k a_\beta$
at bounded cost, and the final displacement is then
$a_\alpha d U'$ in $G$ and $b_1 b_2$ in $M$. The averaged
cross entropy is $h_\alpha+O(1)$ by \eqref{tails}.
The upper entropy bound from \eqref{KL} and the cardinality
of the label set give \eqref{cheap} by the chain rule
and \eqref{gain}. All conditional entropies here are finite,
also by conditioning on a finite label of positive mass
in the preceding density bound.

\smallskip\noindent\emph{Using the same old lift repeatedly.}
Take $r$ independent continuations with underlying choices
$\mathcal D=((k'_u,U'_u,b_{2,u}))_{u=1}^r$.
These are independent of the old lift conditionally on
$(v,w)$ and determine every $z_u$ from $w$. Let $B_u$
record failure or the type and label of success.
For fixed $r$,
\[
 \HH((B_u)_{u=1}^r\mid v,w,\mathcal D)
 \le\sum_{u=1}^r\HH(B_u\mid v,z_u)
 \le r(\log(q+1)+o(n)).
\]
With probability at least $1-q(1-p_1)^r$ there is a
success of each type. Choose one of each. Their cell
centers project within $O(e^{-c n})$ of the points $k m Q_i$
by \eqref{extension} and Lemma~\ref{caps}, where $c>0$
depends on $s,x$. Lemma~\ref{incidence} recovers $k Q_j$
to the same accuracy up to a constant. Fix $s'\in(0,x_j)$
small enough that the converse in Lemma~\ref{caps} puts
all possibilities into one enlarged $\beta'$-cap. This
leaves a list of bounded size for $A$. On failure there are
at most $C e^{L(\beta')}$ choices. Therefore
\[
 \HH(A\mid v,w)=\HH(A\mid v,w,\mathcal D)
 \le r(\log(q+1)+o(n))+O(1)
           +q(1-p_1)^r(L(\beta')+O(1)).
\]
Divide by $n$, take the size limit and then $r\to\infty$.
Equation \eqref{cost} and monotonicity finish the proof.
\end{proof}

\begin{theorem}[Entropy threshold]\label{entropy}
Under the two frame assumptions of Section~\ref{frames},
uniformly for $\norm{x}\le C n$ for each fixed $C$,
\[
 h_x=\min\{L(x),n\}+o(n).
\]
\end{theorem}
\begin{proof}
For each subsequential limit take $V=L$, $H=H_*$
and $D=D_*$ in Lemma~\ref{faces}. The limiting increment
inequalities give increasing differences and the stated
monotonicity and bounds. Proposition~\ref{regular} supplies
the first property and Lemma~\ref{propagate} supplies the
second, using just one sufficiently small $s$. This proves
the formula on every compact rescaled region, since any
sequence witnessing a fixed rescaled error there has a
subsequence with locally uniform convergence.
\end{proof}

\section{Using the slack for mixing}\label{mix}
Let $\theta_r$ be a probability on $K$ supported within
radius $r$ of $1$, and $\lambda_r$ a probability on $G$
supported in $\mathcal O_r$. Use smooth rescaled bumps in
fixed charts at infinity and normalized Haar on small
open subgroups at finite places. Their densities are
bounded by $C r^{-C}$ and translation on either side by
an element at distance at most $\tau$ from $1$ in the
respective group changes their laws in total variation
by $O(\tau r^{-C})$ for $0<\tau\le r\le r_0$. These facts
follow by change of variables, or local constancy in the
non-Archimedean case. We use $*$ for convolution of
probabilities and $\delta_g$ for a point mass.

\begin{lemma}\label{decay}
For any unitary representation $\pi$ of $G$ without
invariant vectors, and $d$ ranging over a fixed compact
set, we have
\[
 \norm{\pi(\lambda_\tau)\pi(a_y d)\pi(\lambda_r)}
 \le C(r\tau)^{-C}e^{-c L(y)}.
\]
\end{lemma}
\begin{proof}
The spherical bounds of Oh \cite[Theorems 1.1 and 1.2]{oh}
give $C e^{-c L(y)}$ for matrix coefficients of
$K$-fixed unit vectors at $a_y$, uniformly over such
representations. Use the singleton consisting of a highest
nonmultipliable root, positive on every chamber ray, and
the rank-one spherical function bound there. The weaker
exponent in the complex symplectic case suffices. Here
$G=G^+$ by simple connectedness and isotropy. The tensor
product $\pi\otimes\bar\pi$ also has no invariant vector.
Indeed a nonzero invariant Hilbert--Schmidt operator would
give a nonzero finite-dimensional subrepresentation by
the spectral theorem, excluded by the Howe--Moore theorem
\cite{hm} for $G$.

For unit vectors $v,w$, integrating
$|\langle\pi(k a_y k')v,w\rangle|^2$ over $K^2$ gives
a coefficient of this tensor representation between
$K$-averaged vectors of norms at most one. Hence the
integral of the absolute value is $O(e^{-c' L(y)})$.
Bound the two bump densities by their suprema and enlarge
their supports (including $d$ on the right) to fixed
compact sets invariant on the inward sides by $K$.
Insert Haar averages over $K$ there and apply the last
bound, uniformly in the remaining vectors. This proves
the assertion without differentiating $\pi$.
\end{proof}

\begin{lemma}\label{insert}
Let $a=a_x a_y d$ with $d$ in a fixed compact part of $Z$.
The following probabilities on $G$ have total variation
distance $O(\tau r^{-C})$:
\[
 \theta_r *\delta_a *\lambda_r,\qquad
 \theta_r *\delta_{a_x}*\lambda_\tau*\lambda_\tau*
       \delta_{a_y d}*\lambda_r.
\]
\end{lemma}
\begin{proof}
For $h$ in the support of $\lambda_\tau*\lambda_\tau$
use the open cell $h=n^- p$ near $1$, with both factors
within $O(\tau)$ of $1$. Write
$a_x n^- a_x^{-1}=k_0 p_0$ by local Iwasawa sections at
$1$. Both new factors are still within $O(\tau)$ of $1$
by contraction of the negative roots. Thus
\[
 a_x h a_y d=k_0\,a\,p_1,\qquad
 p_1=d^{-1}a_y^{-1}(a_x^{-1}p_0 a_x)p\,a_y d
\]
with $p_1$ within $O(\tau)$ of $1$, by backwards
contraction on $P$ and boundedness of $d$. Absorb $k_0$
and $p_1$ into the outer laws and integrate over $h$.
\end{proof}

\begin{theorem}[Mean total variation]\label{tv}
Under the two frame assumptions, for each $\eps>0$ there
are $c,\gamma>0$ such that if $L(a)\ge(1+\eps)n$ and
$e^{-\gamma n}\le r\le r_0$, the kernel $W$ given by
\begin{equation}\label{W}
 (\theta_r*\delta_a*\lambda_r)\ \otimes\
                  \operatorname{Unif}(B)
\end{equation}
satisfies
\[
 \int_Y\norm{W(v,\cdot)-\mu}_{\TV}\,d\mu(v)
       \le C e^{-c n}.
\]
One may translate the entire step on the left and right
by fixed group elements, even depending on $a$ and the
quotient. Below $L(a)\le(1-\eps)n$ the mean distance is at
least $1-C e^{-\eps n}$.
\end{theorem}
\begin{proof}
Write $u=\omega(a)$ and take
$x=\floor{n u/L(a)}$, $y=\floor u-x$ and $a=a_x a_y d$.
Then $L(x)=n+O(1)$, $L(y)\ge\eps n-O(1)$ and $d$ is
bounded. In Lemma~\ref{insert} take
$\tau=e^{-\gamma' n}$ with $\gamma'>\gamma$.
Put the entire $B$ variable into the first part, through
the first $\lambda_\tau$. The density $p_v$ of this
prefix relative to $dw$ satisfies
\begin{equation}\label{prefix}
 p_v(w)\le C(r\tau)^{-C}Q_x(v,w).
\end{equation}
Indeed the lifted density bound of Lemma~\ref{steps}
costs at most the two suprema of the bump densities, and
the support is in the required compact enlargement.

For any small fixed $\eta>0$ the mean mass where
$Q_x(v,w)>e^{-n+\eta n/2}$ under this prefix is exponentially
small in $n$. In fact $-\log Q_x(v,w)$ differs by $O(1)$
from $J_x(vk)$ for the sampled $k\sim\theta_r$, and $vk$
is Haar. Use Theorem~\ref{entropy} and \eqref{tails}.
Discard that mass. If $\gamma,\gamma'$ are small in terms
of $\eta$, the remaining subprobability rows have densities
relative to $\mu$ at most $e^{\eta n}$ by \eqref{prefix},
hence $L^2(\mu)$ norms at most $e^{\eta n/2}$.

On the orthogonal complement of constants the remaining
convolution has operator norm
$C(r\tau)^{-C}e^{-c_0 L(y)}$ by Lemma~\ref{decay} and
ergodicity. The same holds for the adjoint acting on
densities. Choose $\eta<c_0\eps/2$, then $\gamma'$ small
in terms of $\eta$, and finally $\gamma$ sufficiently
small in terms of $\gamma'$ so the error of
Lemma~\ref{insert} is exponentially small. The centered
remaining rows thus have exponentially small $L^2$ norm
after convolution. Restore discarded mass in mean total
variation. This proves the upper bound. Left and right
translations preserve the assertion by invariance of
the starting and reference measures. For the lower bound,
the support of each row has scaled volume $O(e^{L(a)})$
by the geometric volume bound.
\end{proof}

\section{Auxiliary places and arbitrary congruence levels}\label{arithmetic}
We detail why no restriction on the levels is needed in
Theorem~\ref{main}. In particular the levels need not split
as products.

\begin{lemma}\label{nice}
Fix a good finite place $w\notin S$ with $E_w=\Q_p$ and
$H=\mathbf G(E_w)$ split, with split simply connected
integral model $K_w=\mathbf G(\Z_p)$. On
$\Delta(U_w\times U')\backslash(G\times M)$ the two frame
assumptions hold uniformly when $U_w$ is principal of
arbitrary positive depth and $U'$ is arbitrary compact
open away from $S,w$ at finite places.
\end{lemma}
\begin{proof}
Impose only the conditions $U'$ to get an arithmetic
lattice $\Lambda<G\times M\times H$. We use the arithmetic
lattice theorem and strong approximation for simply connected
almost simple groups \cite{pr,rap}. Projection to $H$ is
dense by strong approximation away from $v$, and projection
to $G\times M$ is dense by leaving $w$ unrestricted. The
omitted infinite factors are compact. Thus
\[
 \Lambda\backslash(G\times M\times H)/U_w
 \simeq\Delta(U_w\times U')\backslash(G\times M)
\]
as probability $(G\times M)$-spaces, by reducing the
$H$ component into $U_w$. The $H$ action upstairs is
ergodic since an invariant function lifts to a function of
the other variables invariant under a dense subgroup.
Similarly the $G$ action is ergodic by strong approximation
away from $v$.

There is a finite symmetric Kazhdan set in $H$. To see
this use a split simply connected Chevalley model over
$\Z$ of the specified absolute type. Its integral points
are a lattice in the real split group, so have property
(T) since the rank is at least two \cite{bhv}. They are
dense in $K_w$ by strong approximation. Use a finite
Kazhdan set in this discrete lattice, and add generators
of the split Cartan lattice in $H$ and their inverses.
Almost invariant unit vectors for the resulting set would
be at vanishing distance from $K_w$-invariants by density
and property (T) of the lattice. Cartan decomposition gives
almost invariance uniformly on compact sets. Property (T)
of $H$ proves the assertion.

Compress the uniform average over this finite set to
right $U_w$-invariants by averaging on both sides. The
operator is reversible, retains a uniform gap by ergodicity
and commutes equivariantly with every physical translation.
For a fixed member $s$ the transition degree is at most
$[U_w:U_w\cap s U_w s^{-1}]$, uniformly bounded. Indeed in
a fixed faithful integral embedding, for $U_w=K_w(t)$
the intersection contains $K_w(t+C_s)$ by clearing
denominators. Successive indices are bounded by $p^{m^2}$
for embedding dimension $m$. The atomic probabilities are
therefore bounded below. This gives $R$.
\end{proof}

These assertions pass to covers of bounded degree by
subgroups projecting densely to $M$. The density gives
$G$-ergodicity as above. For the auxiliary walk project a frame,
take an $R$-step, then choose a uniform lift in the fiber.
This is equivariant, reversible, and has gap at least the
smaller of the old gap and one, since it vanishes on the
orthogonal complement of pulled-back functions. The bound
on the least positive mass loses at most the covering degree.

\begin{lemma}\label{choose}
For any $\theta>0$ there is a fixed finite set of split
places as in Lemma~\ref{nice} such that every $\Gamma$ in
Theorem~\ref{main} contains a $\Gamma'$ of index
$[\Gamma:\Gamma']\le C_\theta D^\theta$, giving a cover
of bounded degree of one of the spaces in Lemma~\ref{nice}
and projecting densely to $M$.
\end{lemma}
\begin{proof}
Put $\Delta_0=\Delta(U_0)$ and $B_0=\Gamma_0\cap\Delta_0$.
Take the closure $U$ of $B_0\cap\Gamma$ in $U_0$.
Strong approximation makes $\Delta_0$ dense, so
$\overline{B_0}$ is open of bounded index. The subgroup
$B_0\cap\Gamma$ is relatively open and closed in $B_0$
by the definition of congruence. Hence
$B_0\cap\Delta(U)=B_0\cap\Gamma$ and
$A_0=[U_0:U]\asymp D$ by density in finite coset spaces.

Choose $r$ direct factors $K_j$ of $U_0$ at good split
places of distinct odd rational residue characteristics
$p_j$ and degree one. There are arbitrarily many by
Chebotarev applied to a finite normal extension of $\Q$
containing $E$ and a splitting field, avoiding the bad
integral models. Take a common faithful closed matrix
embedding of dimension $m$ at these places.
The first principal subgroup $K_j(1)$ in its own coordinate
is normal pro-$p_j$ in $U_0$. Thus its index over
$K_j(1)\cap U$ is a power of $p_j$ dividing $A_0$.
For $a_j=v_{p_j}(A_0)$ each element of $K_j(1)$ raised
to $p_j^{a_j}$ belongs to $U$, by the orbit of the identity
coset under the procyclic subgroup it generates. These
powers cover $K_j(1+a_j)$. Indeed for $g$ in this latter
group, $\exp(p_j^{-a_j}\log g)$ is in the first principal
matrix subgroup and belongs to the algebraic group.
To see the last assertion, $\exp(t\log g)$ satisfies the
defining equations for nonnegative integers $t$, hence
on the entire disc of convergence containing $p_j^{-a_j}$
by analytic uniqueness. The odd prime condition ensures
convergence there.

Since $\sum_j a_j\log p_j\le\log A_0$, choose $j$ with
$a_j\log p_j\le(\log A_0)/r$. Take $U'$ to be the
intersection of $U$ with the other factors and set
$\widetilde U=K_j(1+a_j)\times U'$. Then
\[
 \widetilde U\le U,\qquad
 [U:\widetilde U]\le [K_j:K_j(1+a_j)]
   \le C A_0^{m^2/r}.
\]
The first index bound is by projection to the chosen
coordinate. Take $r>m^2/\theta$. Now
$\Gamma'=B_0\cap\Delta(\widetilde U)$ is contained in
$\Gamma$, has the required index, and has index at most
$[\Delta_0:B_0]$ in $\Delta(\widetilde U)$. Its projection
is dense by \eqref{dense}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
In fact Theorem~\ref{tv} applies downstairs on
$\Gamma\backslash(G\times M)$ with $n=\log T+O(1)$ and
the hypothesis \eqref{threshold}. To see this take
$\theta$ in Lemma~\ref{choose} with
$(1+\eps/2)(1+\theta)<1+\eps$. Since $b$ is bounded above,
upstairs we have
\[
 \log T+O(1)\le n'\le(1+\theta)\log T+O(1).
\]
The two frame assumptions hold there by Lemma~\ref{nice}
and the bounded cover argument. Use Theorem~\ref{tv}
with slack $\eps/2$ and $r=T^{-\gamma_1}$ for sufficiently
small $\gamma_1>0$. Projection decreases total variation
and sends Haar to Haar and step laws to the desired laws.
Thus downstairs the mean distance is $O(T^{-c_1})$ for
some $c_1>0$. Take the outer translates by $k_1,k_2$
if requested.

Let $\rho=T^{-\delta_1}$ with $0<\delta_1<\gamma_1$.
Independently choose $g,h$ uniform on $\mathcal O_\rho$.
For $x=\Gamma u$ and $y=\Gamma u'$ sampled as in the
statement form the two frames
\[
 \Gamma u(g,t),\qquad \Gamma u'(h,s).
\]
Their independent laws have densities at most $C\rho^{-C}$
relative to Haar probability on the quotient. Their product
density is thus bounded by $C^2\rho^{-2C}$, absorbed below by
enlarging $C$ before choosing $\delta_1$. Indeed the
analogous base law has this bound by compactness, bounded
overlap and the polynomial lower bound for $|\mathcal O_\rho|$,
and the cosets give uniform lifts. For two independent
Haar frames the probability that the second is outside the
translated support of the step from the first is bounded
by the mean total variation. Hence the same failure for
the displayed pair is $O(T^{-c_1}\rho^{-C})$, a power
saving for sufficiently small $\delta_1$.

On success there exist $(z,b_1)$ in that compact step
support and $\alpha\in\Gamma$ with
\[
 \gamma=u^{-1}\alpha u'=(g z h^{-1},\,t b_1 s^{-1}).
\]
Then $x\gamma=y$ and the transverse condition holds.
Conjugation by $K$ costs a bounded factor in the radius,
so any sufficiently small $0<\delta<\delta_1$ works in
the physical condition for large $T$. Since the desired
event no longer involves $g,h$, this proves the theorem.
\end{proof}

\section{Consequences}
\paragraph{Simultaneous families of targets.}
Fix the data and slack of Theorem~\ref{main}. For any deterministic
list of at most $T^{c/2}$ admissible physical targets, including
independently specified outer rotations, a common sampled pair
of frames admits lifts to every listed target except with probability
$O(T^{-c/2})$. The lift may depend on the target. This follows by
the union bound, with no independence of the success events.
In particular we can cover all outer rotations at once at the
cost of a smaller positive exponent in the radius. The compact
group $K^2$ admits $\mathcal O_\rho$-nets of size $O(\rho^{-C_2})$
by packing in local charts. Choose $\rho=T^{-\delta'}$ with
$0<\delta'<\delta$ and $C_2\delta'<c/2$. Approximate the left
rotation by a left error and the right rotation by a right error.
Both errors are absorbed in the outer neighborhoods after a
fixed-factor enlargement, hence in radius $T^{-\delta'/2}$ for
large $T$. There is no conjugation by the unbounded middle element.

\begin{corollary}[A common sample for a growing family]
Under the hypotheses of Theorem~\ref{main} there is a $\kappa>0$
such that, with probability $1-O(T^{-c/2})$, the same $x,y,t,s$
work for every $k_1 a k_2$ with
$(1+\eps)\log T\le L(a)\le T^\kappa$.
The lifts may differ and the two error radii are $T^{-\kappa/2}$.
\end{corollary}
\begin{proof}
Write $a=a_j d$ with $j=\floor{\omega(a)}$ and $d$ bounded as above.
The positive coefficients of $L$ give $O(T^{l\kappa})$ possible
$j$. Cover the fixed compact sets of $k_1,d,k_2$ by cells of
diameter $O(T^{-\kappa})$ in local coordinates. Their product
needs $O(T^{C_1\kappa})$ cells for a fixed $C_1$, by Euclidean
grids or local field balls. For each $j$ and occupied cell choose
one admissible triple. Take $0<\kappa<\delta$ with
$(l+C_1)\kappa<c/2$. The union bound gives the claimed exceptional
probability for these representatives. For two triples in one cell
the left factors $k_1$ differ by a small left error and the right
factors $d k_2$ by a small right error, both of size $O(T^{-\kappa})$
by compactness and smoothness. Thus the representative's lift works
on the entire cell at the enlarged radii. Neither error passes through
$a_j$, and neither changes the transverse condition.
\end{proof}

Two features of the threshold are useful. It uses the volume
of a prescribed Cartan direction even if this direction is
singular, and the target may involve all the coordinates of
another group.

\begin{corollary}[Metric exponent]\label{metric}
Let $M$ be a product of Archimedean factors, $C_0$ a compact
subgroup, and $X=M/C_0$ of positive real dimension $d_0$,
with an invariant Riemannian metric. Let $f$ be continuous,
positively homogeneous and strictly positive off zero in
$\cl$. Put
\[
 A_f=\max_{u\in\cl,\ f(u)=1}L(u),\qquad
 H(\gamma)=\exp f(\kappa(\gamma_v)).
\]
For almost every $(x_0,y_0)\in X^2$ in invariant measure,
\[
 \lim_{\rho\downarrow0}
 \frac{\log\inf\{H(\gamma):\gamma\in\Gamma_0,\
              d_X(\gamma_M y_0,x_0)<\rho\}}
      {\log(1/\rho)}
       =\frac{\dim X}{A_f}.
\]
Here $d_X(\cdot,\cdot)$ denotes distance. If $C_0$ is
trivial the same exponent holds for approximation of almost
every single point of $M$ by $\gamma_M$.
\end{corollary}
\begin{proof}
Use $B_\rho=\{u:d_X(u C_0,C_0)\le\rho/2\}$.
It is symmetric, of measure comparable to $\rho^{d_0}$,
and satisfies \eqref{growth} since products have quotient
distance at most the sum. For small $j\rho$ use local
polynomial volume growth and for larger $j\rho$ the at
most exponential growth of metric balls, absorbing the
factor $\rho^{-d_0}\ll j^{d_0}$ in $A^j$ in this latter
range. The exponential bound also follows by covering a
fixed ball by finitely many translates of a smaller one
and iterating along geodesics.

Take $\rho=e^{-k}$ for integers $k\to\infty$ and a
maximizer $u$ for $A_f$. Round down the vector
$(1+\eta)d_0 k u/A_f$ for any fixed $\eta>0$. The associated
$a$ satisfies \eqref{threshold} with slack $\eta/2$
and $D=1$ for large $k$. By Theorem~\ref{main} on a
compact exhaustion, the first Borel--Cantelli lemma and
projection to $X$, almost every pair has the desired
approximant for every sufficiently large $k$, with
$\log H(\gamma)\le (1+\eta)d_0 k/A_f+o(k)$ by bounded
Cartan error and continuity.

Conversely the number of $\gamma$ with $\gamma_M$ in a
fixed compact set and $\log H(\gamma)\le R$ is at most
$C(1+R)^l e^{A_f R}$ by packing as in Section~\ref{framefirst} and
rounding the Cartan projection. A compact set of pairs
only uses such transverse components since $C_0$ is compact.
Each $\gamma$ covers measure $O(e^{-k d_0})$ there at
radius $e^{-k}$. Taking $R=(1-\eta)d_0 k/A_f$ gives a
summable bound. Interpolate by monotonicity and let
$\eta\downarrow0$. For $C_0=\{1\}$ write $x_0=t,y_0=s$.
Approximating $t s^{-1}$ by $\gamma_M$ is equivalent to
approximating $t$ by $\gamma_M s$ up to fixed Lipschitz
factors locally. Change variables and use Fubini.
\end{proof}

\subsection*{Example}
Let $\Gamma_0=\SL_d(\Z[1/p])$, $G=\SL_d(\Q_p)$ and
$M=\SL_d(\R)$, with $d\ge3$. Take the least denominator
$p^k$ as height. For Cartan exponents
$u_1\ge\cdots\ge u_d$ of sum zero the log height is
$u_1\log p$ and $L=(\sum_{i<j}(u_i-u_j))\log p$.
With $u_1=k$, each of the first $j$ partial sums is at
most $jk$ and equality holds simultaneously for
$(k,\ldots,k,-(d-1)k)$. Since $L$ is twice the sum of
the proper partial sums times $\log p$, we obtain
$A_f=d(d-1)$. The exponent is
\[
 \frac{d+1}{d}\quad\text{on }\SL_d(\R),\qquad
 \frac{d+2}{2d}\quad\text{on }\SL_d(\R)/\mathrm{SO}_d(\R).
\]
The second value agrees with the optimal result of
\cite{jk,aj}. The upper bound here uses only the single
extremal Cartan type. For example in the full group one
can require the exact $p$-type above at each large $k$
and attain error $p^{-k(d/(d+1)-\eta)}$ for almost every
point, for every fixed $\eta>0$.

\subsection*{Scope}
No effective modulus of convergence in
Theorem~\ref{entropy} is obtained. The slack in
Theorem~\ref{tv} is fixed before the limit, and the power
estimates are for each prescribed target. They do not
give success for all pairs. The rotation argument above keeps the middle Cartan element fixed.
Rank one is absent from the factor argument. The step on
the transverse component uses \eqref{growth}, so there is
no assertion for arbitrary thin sets of a given volume.

\paragraph{Verification files.}
The \href{https://github.com/Aky-lab/higher-rank-flag-recovery/tree/v1.0}{versioned repository}
includes Lean checks of selected steps. These do not formalize the full proof.
\section*{Research support}
We welcome support from AI research laboratories for model access
and computing time to extend this research and its formal verification.

\end{document}